\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,left=25mm,right=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
  \setlength{\emergencystretch}{1em}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Main Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\title{Orthogonality of Translates of Cuspidal Bessel Functions on $\mathrm{GL}_2(\mathbb F_q)$}
\author{Caiwu Gu}
\date{}
\hypersetup{pdftitle={Orthogonality of Translates of Cuspidal Bessel Functions on GL2(Fq)},pdfauthor={Caiwu Gu}}
\begin{document}
\maketitle
\begin{abstract}
We determine when the additive translates of the one-variable Bessel function attached to an irreducible cuspidal representation of $\mathrm{GL}_2(\mathbb F_q)$ are orthonormal. For trivial central character, this occurs precisely when $q\equiv2\pmod3$ and $\operatorname{ord}(\nu)=3$, or when $p=3$, $f$ is odd and $\operatorname{ord}(\nu)=4$. For nontrivial central character, orthonormality never occurs.
\end{abstract}
\section{Introduction}
Let $q=p^f$, and fix a nontrivial additive character $\psi$ of $\mathbb F_q$. Let $\nu$ be a regular multiplicative character of $\mathbb F_{q^2}^\times$, and write $\nu^q(x)=\nu(x^q)$. The regularity condition is $\nu^q\ne\nu$.

The Frobenius orbits of these characters parametrize the irreducible complex cuspidal representations of $\mathrm{GL}_2(\mathbb F_q)$. Let $\rho_\nu$ be the representation attached to $\nu$ \cite[Theorem 6.4]{BH}. Its central character is $\omega_\nu=\nu|_{\mathbb F_q^\times}$, and we put $n=\operatorname{ord}(\nu)$.

Let $J_{\nu,\psi}$ be the normalized Bessel function of $\rho_\nu$, and define $b_\nu:\mathbb F_q\to\mathbb C$ by
\[
b_\nu(a)=J_{\nu,\psi}\!\left(\begin{pmatrix}0&1\\a&0\end{pmatrix}\right),\quad a\in\mathbb F_q^\times,\qquad b_\nu(0)=0.
\]
We study the orthonormality of the translates $a\mapsto b_\nu(a+h)$ for $h\in\mathbb F_q$. The inner product on $\ell^2(\mathbb F_q)$ is
\[
\langle f,g\rangle=\sum_{x\in\mathbb F_q}f(x)\overline{g(x)}.
\]
Throughout, $\delta_{x,y}$ denotes the Kronecker delta. Define the correlation function and the additive Fourier transform by
\[
C_\nu(h)=\sum_{a\in\mathbb F_q}b_\nu(a)\overline{b_\nu(a+h)},
\qquad
\widehat b_\nu(s)=\sum_{a\in\mathbb F_q}b_\nu(a)\psi(-as).
\]

\noindent\textbf{Background.} Bessel functions occur in the Whittaker models of generic representations of finite general linear groups. Piatetski-Shapiro \cite{PS} and Cogdell \cite{Cogdell} discuss their representation-theoretic setting for $\mathrm{GL}_2$. Curtis and Shinoda \cite{CS} study unitary Kloosterman sums in the Gelfand--Graev representation of $\mathrm{GL}_2$. Kable \cite{Kable} relates Legendre, Soto--Andrade and Kloosterman sums through representations of the same group and proves weighted orthogonality relations for families of these sums \cite[Theorem 4.2]{Kable}. Zelingher \cite{Zelingher} expresses special Bessel values in terms of exotic Kloosterman sums for finite general linear groups of arbitrary rank. These works provide the background for our orthogonality question.

\noindent\textbf{Results.} The answer depends on the central character. For a trivial central character, we obtain the following classification.

\Needspace{10\baselineskip}
\begin{maintheorem}\label{thm:main1}
Let $q=p^f$ be a prime power, and let $\psi$ be a nontrivial additive character of $\mathbb F_q$. Let $\nu$ be a regular multiplicative character of $\mathbb F_{q^2}^\times$, and assume that $\rho_\nu$ has trivial central character. The following conditions are equivalent.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item The functions $a\mapsto b_\nu(a+h)$, $h\in \mathbb F_q$, form an orthonormal basis of $\ell^2(\mathbb F_q)$.
\item $C_\nu(h)=\delta_{h,0}$ for every $h\in \mathbb F_q$.
\item $|\widehat b_\nu(s)|=1$ for every $s\in \mathbb F_q$.
\item Either $q\equiv2\pmod3$ and $\operatorname{ord}(\nu)=3$, or $p=3$, $f$ is odd and $\operatorname{ord}(\nu)=4$.
\end{enumerate}
\end{maintheorem}

\Needspace{11\baselineskip}
For a nontrivial central character, the translates are never orthonormal.

\begin{maintheorem}\label{thm:main2}
Let $q=p^f$ be a prime power, and let $\psi$ be a nontrivial additive character of $\mathbb F_q$. Let $\nu$ be a regular multiplicative character of $\mathbb F_{q^2}^\times$, and assume that $\rho_\nu$ has nontrivial central character. Then there exists $s\in \mathbb F_q$ such that
\[
|\widehat b_\nu(s)|\ne1.
\]
In particular, the additive translates of $b_\nu$ do not form an orthonormal basis of $\ell^2(\mathbb F_q)$.
\end{maintheorem}

\noindent\textbf{Proof overview.} Proposition~\ref{prop:fibre} gives character-sum formulas for $b_\nu$ and $\widehat b_\nu$, and proves the normalization of $b_\nu$. Proposition~\ref{prop:additive-criterion} establishes the equivalence of the first three conditions in Main Theorem~\ref{thm:main1} without any restriction on the central character. Theorem~\ref{thm:criterion} uses multiplicative Fourier inversion to express orthonormality as the vanishing of character sums over the nonzero fibres of the Laurent polynomial $P_q$ in \eqref{eq:Pq-definition}. Corollary~\ref{cor:vanish} then gives $c_r(M/n)=0$ for every $r\ge1$, where $M=q^2-1$.

Assume first that the central character is trivial and the translates are orthonormal. Lemma~\ref{lem:fourier-roots} shows that the Fourier values are signed $p$th roots of unity and that $b_\nu$ takes values in $\mathbb Q(\zeta_p)$. Lemma~\ref{lem:joint-fibre} proves the integrality of the joint trace--norm fibre sums. In this case, $\nu^q=\nu^{-1}$. Theorem~\ref{thm:order} applies the integrality result to a generator of $\mathbb F_{q^2}^\times$ and restricts $n$ to $3$, $4$ or $6$.

We next prove sufficiency for the two cases in the classification. In the cubic case, Lemma~\ref{lem:cubic-maps} counts the preimages of two maps on the disjoint union of a norm fibre and $\mathbb F_q^\times$. Lemma~\ref{lem:cubic-sum} uses these counts to express $b_\nu$ as a cubic exponential sum. Theorem~\ref{thm:cubic} evaluates its Fourier transform by the bijectivity of cubing on $\mathbb F_q$. In the quartic case, Lemmas~\ref{lem:quartic-fibre} and \ref{lem:quartic-sum} give explicit formulas for $b_\nu$ and $\widehat b_\nu$ using quadratic character sums. In characteristic three, Theorem~\ref{thm:quartic-char3} uses completion of squares to obtain a quartic exponential sum. Corollary~\ref{cor:quartic} proves the unit-modulus condition using the bijective additive maps $w\mapsto hw^3+h^3w$ for $h\ne0$.

For necessity, Lemma~\ref{lem:nonzero} uses Lucas's theorem to isolate a unique nonzero term in a Laurent coefficient. This contradicts Corollary~\ref{cor:vanish} when $n=6$, or when $n=4$ and $p\ne3$. This proves the first main theorem.

Finally, assume that the central character is nontrivial and the translates are orthonormal. Lemma~\ref{lem:orbit-vanish} extends the vanishing to all exponents $k$ with $\gcd(k,M)=M/n$ in the range $0\le k<M$. Lemma~\ref{lem:local-coefficients} computes the relevant coefficients of $P_q^{q-2}$ and, for $p\ge5$, $P_q^{q-3}$. When $q=2$, the central character is automatically trivial. Lemma~\ref{lem:even-or-small} finds a nonzero coefficient for even $q\ge4$ and for $q\in\{3,5,7\}$. For odd $q>7$, Lemma~\ref{lem:representatives} constructs exponents with the prescribed gcd. Lemma~\ref{lem:odd-witness} uses a $3$-adic valuation argument for $p=3$. For $p\ge5$, it varies the coefficient coordinates. Both methods yield a nonzero coefficient. This contradicts Lemma~\ref{lem:orbit-vanish} and proves the second main theorem.

\noindent\textbf{Organization.} Section~\ref{sec:bessel} introduces the notation, records the Fourier inversion formulas, and gives the Bessel function formulas. Section~\ref{sec:criteria} establishes the orthogonality criteria and restricts the character order. Section~\ref{sec:explicit} treats the cubic and quartic cases. Section~\ref{sec:exclude} proves the first main theorem. Section~\ref{sec:central} proves the second main theorem.

\section{Preliminaries}\label{sec:bessel}
Throughout this section, assume that $\nu$ is regular, with no restriction on $\omega_\nu$. Write $\Tr$ and $\Nm$ for the relative trace and norm of $\mathbb F_{q^2}/\mathbb F_q$, and put $\Psi=\psi\circ\Tr$.

\subsection{Finite fields and character sums}\label{sec:character-sums}
For $x\in\mathbb F_{q^2}$,
\[
\Tr(x)=x+x^q,\qquad \Nm(x)=x^{q+1}.
\]
Set
\[
T_1=\ker(\Nm:\mathbb F_{q^2}^\times\to \mathbb F_q^\times)
=\{x^{q-1}:x\in \mathbb F_{q^2}^\times\}.
\]
The trace is surjective, so $\Psi$ is nontrivial. The norm maps $\mathbb F_{q^2}^\times$ onto $\mathbb F_q^\times$. For $B\in\mathbb F_q^\times$, write
\[
T_B=\{x\in\mathbb F_{q^2}^\times:\Nm(x)=B\}.
\]
Each $T_B$ is a coset of $T_1$ and has $q+1$ elements. A norm condition restricts the sum to the indicated fibre in $\mathbb F_{q^2}^\times$. For a base-field variable $a$, the condition $a\ne0$ means $a\in\mathbb F_q^\times$.

For $x\in \mathbb F_{q^2}^\times$, we have $\nu(x^{q-1})=\nu^q(x)\nu(x)^{-1}$. The description of $T_1$ gives
\begin{equation}\label{eq:regularity-T1}
\nu|_{T_1}=1\ \Longleftrightarrow\ \nu^q=\nu.
\end{equation}
Regularity thus gives $\sum_{u\in T_1}\nu(u)=0$.

For the character-sum identities below, see \cite[\S10.3]{IR}. Let $K$ be either $\mathbb F_q$ or $\mathbb F_{q^2}$, and write $\psi_K=\psi$ or $\Psi$, respectively. The orthogonality relation for additive characters is
\[
\sum_{x\in K}\psi_K(cx)=|K|\delta_{c,0}\qquad(c\in K).
\]
For a multiplicative character $\lambda$ of $K^\times$, define the Gauss sum
\[
G_K(\lambda)=\sum_{x\in K^\times}\lambda(x)\psi_K(x).
\]
We have $G_K(1)=-1$ and $|G_K(\lambda)|^2=|K|$ if $\lambda\ne1$. In particular, every Gauss sum above is nonzero.

For a function $f:\mathbb F_q\to\mathbb C$, we use the additive Fourier transform
\[
\widehat f(s)=\sum_{x\in\mathbb F_q}f(x)\psi(-xs).
\]
The corresponding additive Fourier inversion formula is
\begin{equation}\label{eq:additive-Fourier-inversion}
f(x)=\frac1q\sum_{s\in\mathbb F_q}\widehat f(s)\psi(xs).
\end{equation}
For a function $H:\mathbb F_q^\times\to\mathbb C$, we use the multiplicative Fourier transform
\[
(\mathcal M H)(\mu)=\sum_{h\in\mathbb F_q^\times}H(h)\mu(h),
\]
where $\mu\in\widehat{\mathbb F_q^\times}=\operatorname{Hom}(\mathbb F_q^\times,\mathbb C^\times)$. The corresponding multiplicative Fourier inversion formula is
\begin{equation}\label{eq:multiplicative-Fourier-inversion}
H(h)=\frac1{q-1}\sum_{\mu\in\widehat{\mathbb F_q^\times}}(\mathcal M H)(\mu)\mu^{-1}(h).
\end{equation}
In subsequent sums, $\sum_\mu$ denotes summation over $\widehat{\mathbb F_q^\times}$. The additive and multiplicative inversion formulas follow from additive character orthogonality and from the multiplicative character identity
\[
\frac1{q-1}\sum_\mu\mu(t/h)=\delta_{t,h}\qquad(t,h\in\mathbb F_q^\times),
\]
respectively.

\subsection{Bessel functions}\label{sec:bessel-functions}
For $t\in\mathbb F_q$, put $u(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$, and write $\chi_\nu=\operatorname{tr}\rho_\nu$. The normalized Bessel function is
\[
J_{\nu,\psi}(g)=q^{-1}\sum_{t\in \mathbb F_q}\psi(-t)\chi_\nu(gu(t)),
\qquad g\in\mathrm{GL}_2(\mathbb F_q).
\]
Here $q^{-1}\sum_{t\in \mathbb F_q}\psi(-t)\rho_\nu(u(t))$ projects onto the subspace on which $u(t)$ acts by $\psi(t)$. The cuspidal character values $\chi_\nu(1)=q-1$ and $\chi_\nu(u(t))=-1$ for $t\ne0$ \cite[(6.4.1)]{BH} give
\[
J_{\nu,\psi}(1)=q^{-1}\left(q-1-\sum_{t\ne0}\psi(-t)\right)=1.
\]
\begin{proposition}\label{prop:fibre}
For every $a\in \mathbb F_q^\times$,
\begin{equation}\label{eq:fibre}
b_\nu(a)=-q^{-1}\sum_{\Nm(x)=-a^{-1}}\nu^{-1}(x)\Psi(x).
\end{equation}
Moreover, $\sum_{a\in \mathbb F_q}|b_\nu(a)|^2=1$, and
\begin{equation}\label{eq:fourier}
\widehat b_\nu(s)=-q^{-1}\sum_{x\in \mathbb F_{q^2}^\times}\nu^{-1}(x)
\psi\bigl(\Tr(x)+s/\Nm(x)\bigr)\qquad(s\in \mathbb F_q).
\end{equation}
\end{proposition}
\begin{proof}
Formula \eqref{eq:fibre} follows from \cite[Remark 4.11(4)]{Zelingher}.

We first compute the squared norm of $b_\nu$. Since $\nu$ and $\Psi$ take values in roots of unity, we have
\[
\overline{\nu^{-1}(y)}=\nu(y),\qquad
\overline{\Psi(y)}=\Psi(-y).
\]
Consequently, for $a\in\mathbb F_q^\times$, formula \eqref{eq:fibre} gives
\[
\begin{aligned}
q^2|b_\nu(a)|^2
&=\left(\sum_{\Nm(x)=-a^{-1}}\nu^{-1}(x)\Psi(x)\right)
  \left(\sum_{\Nm(y)=-a^{-1}}\nu(y)\Psi(-y)\right)\\
&=\sum_{\substack{\Nm(x)=-a^{-1}\\\Nm(y)=-a^{-1}}}
  \nu(y/x)\Psi(x-y).
\end{aligned}
\]
As $a$ runs through $\mathbb F_q^\times$, so does $-a^{-1}$. Using $b_\nu(0)=0$, we obtain
\[
q^2\sum_{a\in\mathbb F_q}|b_\nu(a)|^2
=\sum_{\substack{x,y\in\mathbb F_{q^2}^\times\\\Nm(x)=\Nm(y)}}
  \nu(y/x)\Psi(x-y).
\]
Put $u=y/x$. The condition $\Nm(x)=\Nm(y)$ is equivalent to $\Nm(u)=1$, since $\Nm(x)\ne0$. Conversely, every $x\in\mathbb F_{q^2}^\times$ and $u\in T_1$ give such a pair by taking $y=ux$. Hence
\[
q^2\sum_{a\in\mathbb F_q}|b_\nu(a)|^2
=\sum_{u\in T_1}\nu(u)\sum_{x\in\mathbb F_{q^2}^\times}\Psi((1-u)x).
\]
If $u=1$, every summand in the inner sum is $1$. If $u\ne1$, multiplication by $1-u$ permutes $\mathbb F_{q^2}^\times$, and additive character orthogonality gives
\[
\sum_{x\in\mathbb F_{q^2}^\times}\Psi((1-u)x)
=\begin{cases}
q^2-1,&u=1,\\
-1,&u\ne1.
\end{cases}
\]
By regularity and \eqref{eq:regularity-T1}, the restriction $\nu|_{T_1}$ is nontrivial. Hence $\sum_{u\in T_1}\nu(u)=0$, and therefore
\[
\sum_{u\in T_1\setminus\{1\}}\nu(u)=-1.
\]
It follows that
\[
q^2\sum_{a\in\mathbb F_q}|b_\nu(a)|^2
=q^2-1-\sum_{u\in T_1\setminus\{1\}}\nu(u)=q^2.
\]
Dividing by $q^2$ gives the asserted normalization.

Finally, substituting \eqref{eq:fibre} into the definition of the Fourier transform yields
\[
\begin{aligned}
\widehat b_\nu(s)
&=\sum_{a\in\mathbb F_q^\times}b_\nu(a)\psi(-as)\\
&=-q^{-1}\sum_{a\in\mathbb F_q^\times}
  \sum_{\Nm(x)=-a^{-1}}\nu^{-1}(x)\Psi(x)\psi(-as).
\end{aligned}
\]
To justify the change from the double sum to a single sum, consider the indexing set
\[
\mathcal I=\left\{(a,x)\in\mathbb F_q^\times\times\mathbb F_{q^2}^\times:
\Nm(x)=-a^{-1}\right\}.
\]
Since $\Nm(x)\in\mathbb F_q^\times$ for every $x\in\mathbb F_{q^2}^\times$, the defining relation is equivalent to
\[
a=-\Nm(x)^{-1}.
\]
\Needspace{10\baselineskip}
Thus the projection
\[
\mathcal I\longrightarrow\mathbb F_{q^2}^\times,
\qquad (a,x)\longmapsto x,
\]
is a bijection. Indeed, its inverse is the map
\[
x\longmapsto\bigl(-\Nm(x)^{-1},x\bigr),
\]
which is well-defined because $\Nm(x)\ne0$. In particular, each
$x\in\mathbb F_{q^2}^\times$ occurs exactly once in the double sum.
Under this bijection, the additive-character factor satisfies
\[
\psi(-as)
=\psi\bigl(-(-\Nm(x)^{-1})s\bigr)
=\psi\bigl(s/\Nm(x)\bigr).
\]
Consequently,
\[
\begin{aligned}
\widehat b_\nu(s)
&=-q^{-1}\sum_{x\in\mathbb F_{q^2}^\times}
  \nu^{-1}(x)\Psi(x)\psi\bigl(s/\Nm(x)\bigr).
\end{aligned}
\]
It remains to combine the two additive-character factors. By the definition
$\Psi=\psi\circ\Tr$,
\[
\Psi(x)=\psi(\Tr(x)).
\]
Moreover, since $\psi$ is an additive character, it satisfies
\[
\psi(r)\psi(t)=\psi(r+t)
\qquad(r,t\in\mathbb F_q).
\]
Taking $r=\Tr(x)$ and $t=s/\Nm(x)$ gives
\[
\begin{aligned}
\Psi(x)\psi\bigl(s/\Nm(x)\bigr)
&=\psi(\Tr(x))\psi\bigl(s/\Nm(x)\bigr)\\
&=\psi\bigl(\Tr(x)+s/\Nm(x)\bigr).
\end{aligned}
\]
Substituting this identity into the preceding sum, we obtain
\[
\widehat b_\nu(s)
=-q^{-1}\sum_{x\in\mathbb F_{q^2}^\times}
\nu^{-1}(x)\psi\bigl(\Tr(x)+s/\Nm(x)\bigr),
\]
which is exactly \eqref{eq:fourier}.
\end{proof}

\Needspace{5\baselineskip}
\section{Orthogonality criteria and character order}\label{sec:criteria}
Throughout this section, $\nu$ is regular. We use the Laurent polynomial
\begin{equation}\label{eq:Pq-definition}
P_q(X)=(1-X)(1-X^q)(1-X^{-(q+1)})\in\mathbb F_p[X,X^{-1}].
\end{equation}
For $u\in\mathbb F_{q^2}^\times$, its value is given by
\begin{equation}\label{eq:Pq-evaluation}
P_q(u)=\Nm(1-u)\bigl(1-\Nm(u)^{-1}\bigr)\in \mathbb F_q.
\end{equation}
In particular, $P_q(u)=0$ if and only if $\Nm(u)=1$.

\subsection{Fourier criteria}
\begin{proposition}\label{prop:additive-criterion}
For any regular $\nu$, the following conditions are equivalent.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item The translates of $b_\nu$ form an orthonormal basis of $\ell^2(\mathbb F_q)$.
\item $C_\nu(h)=\delta_{h,0}$ for every $h\in \mathbb F_q$.
\item $|\widehat b_\nu(s)|=1$ for every $s\in \mathbb F_q$.
\end{enumerate}
\end{proposition}
\begin{proof}
\noindent\textit{$(\mathrm{i})\Longleftrightarrow(\mathrm{ii})$.}
For $u,v\in\mathbb F_q$, the definition of the inner product and the substitution $a=x+u$ give
\[
\begin{aligned}
\langle b_\nu(\cdot+u),b_\nu(\cdot+v)\rangle
&=\sum_{x\in\mathbb F_q}b_\nu(x+u)\overline{b_\nu(x+v)}\\
&=\sum_{a\in\mathbb F_q}b_\nu(a)\overline{b_\nu(a+v-u)}\\
&=C_\nu(v-u).
\end{aligned}
\]
Since $\delta_{u,v}=\delta_{v-u,0}$ and every $h\in\mathbb F_q$ occurs as a difference $v-u$, we have
\[
\begin{aligned}
&\langle b_\nu(\cdot+u),b_\nu(\cdot+v)\rangle=\delta_{u,v}
  \quad(u,v\in\mathbb F_q)\\
&\qquad\Longleftrightarrow\quad C_\nu(h)=\delta_{h,0}
  \quad(h\in\mathbb F_q).
\end{aligned}
\]
The family consists of $q$ translates in the $q$-dimensional space $\ell^2(\mathbb F_q)$. Hence it is an orthonormal basis if and only if it is orthonormal. This proves $(\mathrm{i})\Longleftrightarrow(\mathrm{ii})$.

\noindent\textit{$(\mathrm{ii})\Longleftrightarrow(\mathrm{iii})$.}
Since $\overline{\psi(-sc)}=\psi(sc)$, expanding the product of $\widehat b_\nu(s)$ and its complex conjugate gives
\[
\begin{aligned}
|\widehat b_\nu(s)|^2
&=\left(\sum_{a\in\mathbb F_q}b_\nu(a)\psi(-as)\right)
  \left(\sum_{c\in\mathbb F_q}\overline{b_\nu(c)}\psi(cs)\right)\\
&=\sum_{a,c\in\mathbb F_q}b_\nu(a)\overline{b_\nu(c)}\psi(s(c-a))\\
&=\sum_{h\in\mathbb F_q}\psi(sh)
  \sum_{a\in\mathbb F_q}b_\nu(a)\overline{b_\nu(a+h)}\\
&=\sum_{h\in\mathbb F_q}C_\nu(h)\psi(sh).
\end{aligned}
\]
Here the third equality uses the bijection $(a,c)\mapsto(a,h)$, where $h=c-a$. Replacing $s$ by $-s$ in the preceding identity shows that the additive Fourier transform of $C_\nu$ is
\[
\widehat{C_\nu}(s):=\sum_{h\in\mathbb F_q}C_\nu(h)\psi(-hs)
=|\widehat b_\nu(-s)|^2.
\]
Applying the additive Fourier inversion formula \eqref{eq:additive-Fourier-inversion} to $C_\nu$, and then changing the summation variable from $s$ to $-s$, gives
\[
\begin{aligned}
C_\nu(h)
&=q^{-1}\sum_{s\in\mathbb F_q}\widehat{C_\nu}(s)\psi(sh)\\
&=q^{-1}\sum_{s\in\mathbb F_q}|\widehat b_\nu(-s)|^2\psi(sh)\\
&=q^{-1}\sum_{s\in\mathbb F_q}|\widehat b_\nu(s)|^2\psi(-sh).
\end{aligned}
\]
If $C_\nu(h)=\delta_{h,0}$ for all $h$, the first identity gives $|\widehat b_\nu(s)|^2=\psi(0)=1$ for every $s$. Conversely, if $|\widehat b_\nu(s)|=1$ for all $s$, inversion and additive character orthogonality give
\[
C_\nu(h)=q^{-1}\sum_{s\in\mathbb F_q}\psi(-sh)=\delta_{h,0}.
\]
This proves $(\mathrm{ii})\Longleftrightarrow(\mathrm{iii})$.
\end{proof}

Proposition~\ref{prop:fibre} gives $C_\nu(0)=1$. It remains to test whether $C_\nu$ vanishes on $\mathbb F_q^\times$. Taking its multiplicative Fourier transform expresses this condition in terms of the sums of $\nu$ over the nonzero fibres of $P_q$.
\Needspace{7\baselineskip}
\begin{theorem}\label{thm:criterion}
The following conditions are equivalent.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item The translates of $b_\nu$ form an orthonormal basis of $\ell^2(\mathbb F_q)$.
\item For every multiplicative character $\mu$ of $\mathbb F_q^\times$,
\[
A_\nu(\mu):=\sum_{\substack{u\in \mathbb F_{q^2}^\times\\\Nm(u)\ne1}}\nu(u)\mu(P_q(u))=0.
\]
\item For every $v\in \mathbb F_q^\times$,
\[
\sum_{\substack{u\in \mathbb F_{q^2}^\times\\P_q(u)=v}}\nu(u)=0.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
\noindent\textit{$(1)\Longleftrightarrow(2)$.}
Fix $h\in\mathbb F_q^\times$. Since $b_\nu(0)=0$, the terms $a=0,-h$ do not contribute to $C_\nu(h)$. By \eqref{eq:fibre}, using $\overline{\nu^{-1}(y)}=\nu(y)$ and $\overline{\Psi(y)}=\Psi(-y)$, we obtain
\begin{align*}
q^2 C_\nu(h)&=q^2\sum_{a\ne0,-h}b_\nu(a)\overline{b_\nu(a+h)}\\
&=\sum_{a\ne0,-h}\left(\sum_{\Nm(x)=-a^{-1}}\nu^{-1}(x)\Psi(x)\right)
\left(\sum_{\Nm(y)=-(a+h)^{-1}}\nu(y)\Psi(-y)\right)\\
&=\sum_{a\ne0,-h}\ \sum_{\substack{\Nm(x)=-a^{-1}\\\Nm(y)=-(a+h)^{-1}}}
\nu(y/x)\Psi(x-y).
\end{align*}
\smallskip
\noindent\textit{Change of variables.}
We now justify the change of variables and the resulting summation
range. Define
\[
\begin{aligned}
\mathcal D_h=\bigl\{(a,x,y)\in&
(\mathbb F_q\setminus\{0,-h\})\times
(\mathbb F_{q^2}^\times)^2:\\
&\Nm(x)=-a^{-1},\quad
\Nm(y)=-(a+h)^{-1}\bigr\}
\end{aligned}
\]
and
\[
\mathcal J_h=
\left\{(u,z)\in(\mathbb F_{q^2}^\times)^2:
\Nm(u)\ne1,\quad
\Nm(z)=\frac{P_q(u)}h\right\}.
\]
The last sum above can then be written as
\[
q^2C_\nu(h)=
\sum_{(a,x,y)\in\mathcal D_h}
\nu(y/x)\Psi(x-y).
\]
Consider the map
\[
\varphi_h:\mathcal D_h\longrightarrow\mathcal J_h,
\qquad
(a,x,y)\longmapsto
\left(\frac yx,x-y\right).
\]
For $(a,x,y)\in\mathcal D_h$, put
\[
u=\frac yx,\qquad z=x-y,\qquad w=\Nm(u).
\]
By multiplicativity of the norm and the two defining norm conditions,
\[
\begin{aligned}
w
&=\Nm(y/x)
 =\frac{\Nm(y)}{\Nm(x)}\\
&=\frac{-(a+h)^{-1}}{-a^{-1}}
 =\frac{a}{a+h}.
\end{aligned}
\]
Since $a$ and $a+h$ are nonzero and $h\ne0$, we have
$w\in\mathbb F_q^\times$ and $w\ne1$. Solving the last identity
for $a$ gives
\[
a=\frac{hw}{1-w},\qquad
a+h=\frac{h}{1-w}.
\]
It follows that
\[
\begin{aligned}
\Nm(x)
&=-a^{-1}
 =-\frac{1-w}{hw}
 =\frac{1-w^{-1}}h.
\end{aligned}
\]
Moreover, $w\ne1$ implies $u\ne1$, so $z=(1-u)x$ is nonzero.
A further application of the multiplicativity of the norm yields
\[
\begin{aligned}
\Nm(z)
&=\Nm(1-u)\Nm(x)\\
&=\frac{\Nm(1-u)(1-\Nm(u)^{-1})}{h}\\
&=\frac{P_q(u)}h.
\end{aligned}
\]
Thus $\varphi_h$ maps $\mathcal D_h$ into $\mathcal J_h$.

Conversely, let $(u,z)\in\mathcal J_h$ and put
$w=\Nm(u)$. Since $w\ne1$, we have $u\ne1$, and we may define
\[
a=\frac{hw}{1-w},\qquad
x=\frac{z}{1-u},\qquad
y=ux.
\]
These elements are well-defined, with $x,y\ne0$. Also,
\[
a\ne0,\qquad a+h=\frac{h}{1-w}\ne0.
\]
Using the defining relation $\Nm(z)=P_q(u)/h$ and the identity
$P_q(u)=\Nm(1-u)(1-w^{-1})$, we obtain
\[
\begin{aligned}
\Nm(x)
&=\frac{\Nm(z)}{\Nm(1-u)}\\
&=\frac{1-w^{-1}}h
 =-a^{-1}.
\end{aligned}
\]
Similarly,
\[
\begin{aligned}
\Nm(y)
&=w\Nm(x)
 =\frac{w-1}{h}
 =-(a+h)^{-1}.
\end{aligned}
\]
Finally, the definitions give
\[
\frac yx=u,\qquad x-y=(1-u)x=z.
\]
Hence this construction is inverse to $\varphi_h$, so the change of
variables defines a bijection
\[
\mathcal D_h\longleftrightarrow\mathcal J_h.
\]

It remains to transform the summand. Since multiplicative and
additive characters take values of absolute value one,
\[
\begin{aligned}
&\nu^{-1}(x)\Psi(x)
  \overline{\nu^{-1}(y)\Psi(y)}\\
&=\nu^{-1}(x)\nu(y)\Psi(x)\Psi(-y)\\
&=\nu(y/x)\Psi(x-y)\\
&=\nu(u)\Psi(z).
\end{aligned}
\]
Here we used $\overline{\nu^{-1}(y)}=\nu(y)$ and
$\overline{\Psi(y)}=\Psi(-y)$. Combining this identity with the
bijection, we get
\[
\begin{aligned}
q^2C_\nu(h)
&=\sum_{(u,z)\in\mathcal J_h}\nu(u)\Psi(z)\\
&=\sum_{\substack{u\in\mathbb F_{q^2}^\times\\
                    \Nm(u)\ne1}}
  \nu(u)
  \sum_{\substack{z\in\mathbb F_{q^2}^\times\\
                    \Nm(z)=P_q(u)/h}}
  \Psi(z).
\end{aligned}
\]
Dividing by $q^2$ gives
\begin{equation}\label{eq:criterion-correlation}
C_\nu(h)=\frac1{q^2}
\sum_{\Nm(u)\ne1}\nu(u)
\sum_{\Nm(z)=P_q(u)/h}\Psi(z).
\end{equation}
\Needspace{7\baselineskip}
\smallskip
\noindent\textit{Multiplicative Fourier inversion.}
We use the multiplicative Fourier transform of Section~\ref{sec:character-sums}, writing $\mathcal M C_\nu$ for the transform of the restriction of $C_\nu$ to $\mathbb F_q^\times$. In \eqref{eq:criterion-correlation}, fix $u$ with $\Nm(u)\ne1$. Then $P_q(u)\ne0$. The condition on the inner sum is
\[
\Nm(z)=\frac{P_q(u)}h,
\]
which is equivalent to
\[
h=\frac{P_q(u)}{\Nm(z)}.
\]
For this fixed $u$, the map
\[
z\longmapsto \frac{P_q(u)}{\Nm(z)}
\]
therefore assigns to each $z\in\mathbb F_{q^2}^\times$ exactly one value
$h\in\mathbb F_q^\times$. Conversely, every pair $(h,z)$ satisfying the
norm condition arises in this way. Thus, when we sum over $h$ and then
$z$ subject to the norm condition, we may sum over all
$z\in\mathbb F_{q^2}^\times$ instead. By multiplicativity of $\mu$,
\[
\mu\left(\frac{P_q(u)}{\Nm(z)}\right)
=\mu(P_q(u))\mu^{-1}(\Nm(z)).
\]
Consequently,
\begin{align*}
(\mathcal M C_\nu)(\mu)
&=\frac1{q^2}\sum_{\Nm(u)\ne1}\nu(u)
  \sum_{z\in\mathbb F_{q^2}^\times}
  \Psi(z)\mu\left(\frac{P_q(u)}{\Nm(z)}\right)\\
&=\frac1{q^2}
  \left(\sum_{\Nm(u)\ne1}\nu(u)\mu(P_q(u))\right)
  \left(\sum_{z\in\mathbb F_{q^2}^\times}
  \Psi(z)\mu^{-1}(\Nm(z))\right)\\
&=\frac1{q^2}A_\nu(\mu)
  G_{\mathbb F_{q^2}}(\mu^{-1}\circ\Nm).
\end{align*}
The last equality is the definition of the Gauss sum over
$\mathbb F_{q^2}$, with additive character $\Psi$.
Since the norm map is surjective, the character
$\mu^{-1}\circ\Nm$ is trivial if and only if $\mu$ is trivial.
The Gauss-sum identities in Section~\ref{sec:character-sums} therefore give
\[
\left|G_{\mathbb F_{q^2}}(\mu^{-1}\circ\Nm)\right|
=\begin{cases}
1,&\mu=1,\\
q,&\mu\ne1.
\end{cases}
\]
In particular, this Gauss sum is nonzero for every $\mu$.
Proposition~\ref{prop:fibre} gives $C_\nu(0)=1$. Hence, by
Proposition~\ref{prop:additive-criterion}, condition (1) is equivalent to
$C_\nu(h)=0$ for every $h\in\mathbb F_q^\times$.
The multiplicative Fourier inversion formula
\eqref{eq:multiplicative-Fourier-inversion}, applied to the restriction
of $C_\nu$ to $\mathbb F_q^\times$, shows that this is equivalent to
$(\mathcal M C_\nu)(\mu)=0$ for every $\mu$. Since the Gauss factor above
never vanishes, we conclude that
\begin{align*}
(1)&\Longleftrightarrow C_\nu(h)=0\quad(h\in\mathbb F_q^\times)\\
&\Longleftrightarrow (\mathcal M C_\nu)(\mu)=0\quad(\text{all }\mu)\\
&\Longleftrightarrow A_\nu(\mu)=0\quad(\text{all }\mu)\Longleftrightarrow(2).
\end{align*}
\noindent\textit{$(2)\Longleftrightarrow(3)$.}
By the preceding observation, $P_q(u)=0$ if and only if
$u\in T_1$, or equivalently $\Nm(u)=1$. Thus the restriction of
$P_q$ to $\mathbb F_{q^2}^\times\setminus T_1$ takes values in
$\mathbb F_q^\times$. Moreover, the fibres of this restriction are
pairwise disjoint and cover its domain: every
$u\in\mathbb F_{q^2}^\times\setminus T_1$ belongs to the unique
fibre corresponding to $v=P_q(u)\in\mathbb F_q^\times$.

For each $v\in\mathbb F_q^\times$, put
\[
S_\nu(v):=
\sum_{\substack{u\in\mathbb F_{q^2}^\times\\P_q(u)=v}}\nu(u).
\]
Grouping the terms in the definition of $A_\nu(\mu)$ according to
the value $v=P_q(u)$, and using the preceding partition, gives
\begin{align*}
A_\nu(\mu)
&=\sum_{\substack{u\in\mathbb F_{q^2}^\times\\\Nm(u)\ne1}}
  \nu(u)\mu(P_q(u))\\
&=\sum_{v\in\mathbb F_q^\times}
  \mu(v)
  \sum_{\substack{u\in\mathbb F_{q^2}^\times\\P_q(u)=v}}\nu(u)\\
&=\sum_{v\in\mathbb F_q^\times}S_\nu(v)\mu(v).
\end{align*}
By the definition in Section~\ref{sec:character-sums}, the last expression
is the multiplicative Fourier transform of the function
$S_\nu:\mathbb F_q^\times\to\mathbb C$.

Applying the multiplicative Fourier inversion formula
\eqref{eq:multiplicative-Fourier-inversion} to $S_\nu$, we obtain
\[
S_\nu(v)=\frac1{q-1}\sum_\mu A_\nu(\mu)\mu^{-1}(v),
\qquad v\in\mathbb F_q^\times.
\]
For clarity, this identity follows by substituting the expression for
$A_\nu(\mu)$ and using multiplicative character orthogonality:
\begin{align*}
\frac1{q-1}\sum_\mu A_\nu(\mu)\mu^{-1}(v)
&=\frac1{q-1}\sum_\mu
  \sum_{t\in\mathbb F_q^\times}S_\nu(t)\mu(t)\mu^{-1}(v)\\
&=\sum_{t\in\mathbb F_q^\times}S_\nu(t)
  \left(\frac1{q-1}\sum_\mu\mu(tv^{-1})\right)\\
&=\sum_{t\in\mathbb F_q^\times}S_\nu(t)\delta_{t,v}\\
&=S_\nu(v).
\end{align*}
The penultimate equality is the multiplicative character orthogonality relation. It follows that if $A_\nu(\mu)=0$ for every $\mu$, then
$S_\nu(v)=0$ for every $v\in\mathbb F_q^\times$.
Conversely, if $S_\nu(v)=0$ for every $v\in\mathbb F_q^\times$,
then the expression
$A_\nu(\mu)=\sum_{v\in\mathbb F_q^\times}S_\nu(v)\mu(v)$
shows that $A_\nu(\mu)=0$ for every $\mu$.
Thus conditions (2) and (3) are equivalent.
\end{proof}

Put $M=q^2-1$. For $r\ge1$, define the coefficients $c_r(k)\in\mathbb F_p$, indexed modulo $M$, by
\begin{equation}\label{eq:coefficients-cr}
P_q(X)^r=\sum_{k=0}^{M-1}c_r(k)X^k
\quad\text{in }\mathbb F_p[X,X^{-1}]/(X^M-1).
\end{equation}
Equivalently, $c_r(k)$ is the sum modulo $p$ of the Laurent coefficients with exponents congruent to $k$ modulo $M$. Since $u^M=1$ on $\mathbb F_{q^2}^\times$, the identity in \eqref{eq:coefficients-cr} can be evaluated at every $u\in \mathbb F_{q^2}^\times$.
\begin{corollary}\label{cor:vanish}
If the equivalent conditions of Theorem~\ref{thm:criterion} hold, then for every integer $r\ge1$,
\[
c_r(M/n)=0,\qquad n=\operatorname{ord}(\nu).
\]
\end{corollary}
\begin{proof}
Put $d=M/n$ and let $g$ generate $\mathbb F_{q^2}^\times$. Both $\zeta=\nu(g)$ and $g^{-d}$ have order $n$. Since $n\mid M=q^2-1$, we have $p\nmid n$. Hence $X^n-1$ is separable over $\mathbb F_p$, because its derivative $nX^{n-1}$ does not vanish at any root. Reducing
\[
X^n-1=\prod_{e\mid n}\Phi_e(X)
\]
modulo $p$ therefore gives a factorization into pairwise coprime polynomials $\overline{\Phi}_e$. The element $g^{-d}$ has exact order $n$, so it is a root of $X^n-1$ but not of $X^e-1$ for any proper divisor $e$ of $n$. It must therefore be a root of $\overline{\Phi}_n$.
Since $\mathbb Z[\zeta]\simeq\mathbb Z[X]/(\Phi_n(X))$, reducing
integer coefficients modulo $p$ and then evaluating at $g^{-d}$ therefore
defines a ring homomorphism
\[
\varphi:\mathbb Z[\zeta]\longrightarrow \mathbb F_{q^2},
\qquad \zeta\longmapsto g^{-d}.
\]
For every $u=g^j\in \mathbb F_{q^2}^\times$, we have
\[
\varphi(\nu(u))=\varphi(\zeta^j)=g^{-dj}=u^{-d}.
\]
By condition~(3) of Theorem~\ref{thm:criterion}, applying $\varphi$ to each nonzero fibre sum gives
\[
\sum_{P_q(u)=v}u^{-d}=0\quad\text{in }\mathbb F_{q^2}\qquad(v\in\mathbb F_q^\times).
\]
Multiply this identity by $v^r$ and sum over $v\in\mathbb F_q^\times$. Since $r\ge1$, the missing fibre $P_q(u)=0$ contributes zero to the resulting weighted sum. Evaluating the identity in \eqref{eq:coefficients-cr} at $u$ then gives
\begin{align*}
0&=\sum_{v\in \mathbb F_q^\times}v^r\sum_{P_q(u)=v}u^{-d}\\
 &=\sum_{u\in \mathbb F_{q^2}^\times}u^{-d}P_q(u)^r\\
 &=\sum_{k=0}^{M-1}c_r(k)\sum_{u\in \mathbb F_{q^2}^\times}u^{k-d}\\
 &=M c_r(d)=-c_r(d).
\end{align*}
Indeed, writing $u=g^j$ and summing the geometric progression gives
\[
\sum_{u\in\mathbb F_{q^2}^\times}u^{k-d}
=\sum_{j=0}^{M-1}(g^{k-d})^j
=\begin{cases}M,&k=d,\\0,&k\ne d,\end{cases}
\]
for $0\le k<M$. The multiplier is $M=q^2-1=-1$ in $\mathbb F_{q^2}$. Hence $c_r(d)=0$.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Restriction on the character order}\label{sec:order}
Assume $\omega_\nu=1$ throughout this subsection. Put $n=\operatorname{ord}(\nu)$. The character $\nu$ is trivial on $\mathbb F_q^\times$, so it factors through the cyclic quotient $\mathbb F_{q^2}^\times/\mathbb F_q^\times$ of order $q+1$. Thus
\[
n\mid q+1.
\]
For every $x\in\mathbb F_{q^2}^\times$, the norm $\Nm(x)$ lies in $\mathbb F_q^\times$. Hence
\[
1=\nu(\operatorname{Nm}(x))
 =\nu(x^{q+1})=\nu(x)\nu(x^q).
\]
It follows that $\nu^q=\nu^{-1}$. Regularity gives $\nu^q\ne\nu$, so $\nu^2\ne1$ and $n>2$.

Write $\zeta_m$ for a primitive $m$th root of unity.
\Needspace{8\baselineskip}
\begin{lemma}\label{lem:fourier-roots}
Suppose $\omega_\nu=1$ and the translates of $b_\nu$ are orthonormal. Then
\[
\widehat b_\nu(s)\in\{\pm\zeta_p^j:j\in\mathbb Z\}\quad(s\in \mathbb F_q),\qquad
b_\nu(a)\in\mathbb Q(\zeta_p)\quad(a\in \mathbb F_q).
\]
\end{lemma}
\begin{proof}
Fix $s\in\mathbb F_q$ and put $\alpha=\widehat b_\nu(s)$ and $E=\mathbb Q(\zeta_n,\zeta_p)$. By \eqref{eq:fourier} and Proposition~\ref{prop:additive-criterion},
\[
\beta:=q\alpha\in\mathcal O_E,\qquad \beta\overline\beta=q^2,
\]
where $\mathcal O_E$ is the ring of integers of $E$.

First we prove that $\alpha$ is an algebraic integer. Let $\mathfrak P$ be any prime ideal of $\mathcal O_E$ above $p$. Since $q\equiv-1\pmod n$ and $\zeta_p\equiv1\pmod{\mathfrak P}$ (in characteristic $p$, $X^p-1=(X-1)^p$),
\[
\zeta_n^q=\overline{\zeta_n},\qquad
\zeta_p^q\equiv\overline{\zeta_p}\pmod{\mathfrak P}.
\]
As $\mathcal O_E=\mathbb Z[\zeta_n,\zeta_p]$ \cite[Ch.~2]{Washington}, the $q$th-power Frobenius and complex conjugation agree modulo $\mathfrak P$ on the generators and on the integers. Hence
\[
z^q\equiv\overline z\pmod{\mathfrak P}\qquad(z\in\mathcal O_E).
\]
Because $\mathcal O_E/\mathfrak P$ is a field, the Frobenius map
$z\mapsto z^q$ is injective there. Hence
\[
z\in\mathfrak P
\Longleftrightarrow z^q\in\mathfrak P
\Longleftrightarrow \overline z\in\mathfrak P.
\]
The last equivalence says precisely that $\mathfrak P=\overline{\mathfrak P}$.
Thus every prime ideal of $\mathcal O_E$ above $p$ is fixed by complex
conjugation.

Now the principal ideals satisfy
\[
(\beta)(\overline\beta)=(q)^2.
\]
Every prime ideal dividing $(\beta)$ must therefore divide $(q)$, so it
lies above $p$. Since all these prime ideals are fixed by conjugation,
complex conjugation leaves the prime-ideal factorization of $(\beta)$
unchanged. Thus $(\overline\beta)=(\beta)$. It follows that
\[
(\beta)^2=(q)^2.
\]
Writing both sides as products of prime ideals and comparing the exponent
of each prime ideal gives $(\beta)=(q)$. In particular,
$\beta\in(q)$, and therefore $\alpha=\beta/q\in\mathcal O_E$.

Since $E/\mathbb Q$ is abelian, each $\sigma\in\operatorname{Gal}(E/\mathbb Q)$ commutes with complex conjugation. Therefore
\[
|\sigma(\alpha)|^2=\sigma(\alpha\overline\alpha)=1.
\]
By Kronecker's theorem, $\alpha$ is a root of unity. The roots of unity in $E$ are generated by $-1,\zeta_n,\zeta_p$ \cite[Ch.~2]{Washington}, so $\alpha=\pm\zeta_n^i\zeta_p^j$ for some integers $i,j$.

It remains to eliminate the $n$th-root factor. Since $\gcd(n,p)=1$, the Chinese remainder theorem gives an integer $e$ satisfying $e\equiv-1\pmod n$ and $e\equiv1\pmod p$. Thus there is an automorphism $\tau$ of $E=\mathbb Q(\zeta_{np})$ sending $\zeta_n$ to $\zeta_n^{-1}$ and fixing $\zeta_p$. Applying $\tau$ to \eqref{eq:fourier}, then substituting $x=y^q$, gives
\begin{align*}
\tau(\alpha)&=-q^{-1}\sum_{x\in\mathbb F_{q^2}^\times}\nu(x)\psi(\Tr(x)+s/\Nm(x))\\
&=-q^{-1}\sum_{y\in\mathbb F_{q^2}^\times}\nu(y^q)\psi(\Tr(y^q)+s/\Nm(y^q))\\
&=-q^{-1}\sum_{y\in\mathbb F_{q^2}^\times}\nu^{-1}(y)\psi(\Tr(y)+s/\Nm(y))=\alpha.
\end{align*}
Here we use $\nu^q=\nu^{-1}$ and the Frobenius invariance of trace and norm. Comparing $\tau(\alpha)=\pm\zeta_n^{-i}\zeta_p^j$ with $\alpha=\pm\zeta_n^i\zeta_p^j$ gives $\zeta_n^{2i}=1$. Hence $\zeta_n^i\in\{1,-1\}$ and $\alpha=\pm\zeta_p^j$.
Finally, Fourier inversion gives
\[
b_\nu(a)=q^{-1}\sum_{s\in\mathbb F_q}\widehat b_\nu(s)\psi(as)\in\mathbb Q(\zeta_p)\qquad(a\in\mathbb F_q).
\]
\end{proof}

\begin{lemma}\label{lem:joint-fibre}
Suppose $\omega_\nu=1$ and $b_\nu(a)\in\mathbb Q(\zeta_p)$ for every $a\in \mathbb F_q$. Then
\[
F_B(t):=\sum_{\substack{\Tr(x)=t\\\Nm(x)=B}}\nu^{-1}(x)\in\mathbb Z
\qquad(t\in \mathbb F_q,\ B\in \mathbb F_q^\times).
\]
\end{lemma}
\begin{proof}
Fix $B\in\mathbb F_q^\times$. Additive orthogonality applied to the trace condition gives
\begin{align*}
F_B(t)&=\sum_{x\in T_B}\nu^{-1}(x)\frac1q\sum_{c\in\mathbb F_q}\psi(c(\Tr(x)-t))\\
&=\frac1q\sum_{c\in\mathbb F_q}\psi(-ct)
\sum_{x\in T_B}\nu^{-1}(x)\psi(c\Tr(x)).
\end{align*}
For $c=0$, choose $x_B\in T_B$. Since $T_B=x_BT_1$ and $\nu|_{T_1}$ is nontrivial, the inner sum is
\[
\sum_{x\in T_B}\nu^{-1}(x)=\nu^{-1}(x_B)\sum_{u\in T_1}\nu^{-1}(u)=0.
\]
For $c\ne0$, the substitution $y=cx$ maps $T_B$ bijectively onto $T_{c^2B}$. Indeed, $\Nm(cx)=c^2\Nm(x)$ and its inverse is multiplication by $c^{-1}$. Since $\omega_\nu=1$, we have $\nu(c)=1$; together with $\Tr(cx)=c\Tr(x)$, this gives
\begin{align*}
\sum_{x\in T_B}\nu^{-1}(x)\psi(c\Tr(x))
&=\sum_{y\in T_{c^2B}}\nu^{-1}(c^{-1}y)\psi(\Tr(y))\\
&=\sum_{y\in T_{c^2B}}\nu^{-1}(y)\Psi(y)\\
&=-qb_\nu(-1/(c^2B)),
\end{align*}
by \eqref{eq:fibre}. Substitution into the preceding inversion formula yields
\[
F_B(t)=-\sum_{c\in\mathbb F_q^\times}b_\nu(-1/(c^2B))\psi(-ct)\in\mathbb Q(\zeta_p).
\]
On the other hand, $F_B(t)$ is a sum of $n$th roots of unity, so $F_B(t)\in\mathbb Z[\zeta_n]$. The cyclotomic degree formula and $\gcd(n,p)=1$ give
\[
[\mathbb Q(\zeta_n,\zeta_p):\mathbb Q]
=\phi(np)=\phi(n)\phi(p),
\]
where $\phi$ is Euler's totient function. As both cyclotomic fields are Galois over $\mathbb Q$, the compositum degree formula implies
\[
[\mathbb Q(\zeta_n)\cap\mathbb Q(\zeta_p):\mathbb Q]
=\frac{\phi(n)\phi(p)}{\phi(np)}=1.
\]
Thus $F_B(t)$ is a rational algebraic integer, and hence belongs to $\mathbb Z$.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:order}
Suppose $\omega_\nu=1$ and the translates of $b_\nu$ are orthonormal. Then
\[
\operatorname{ord}(\nu)\in\{3,4,6\}.
\]
\end{theorem}
\begin{proof}
By Lemmas~\ref{lem:fourier-roots} and \ref{lem:joint-fibre}, $F_B(t)\in\mathbb Z$ for all $t\in\mathbb F_q$ and $B\in\mathbb F_q^\times$.
Choose a generator $g$ of $\mathbb F_{q^2}^\times$. Its minimal
polynomial over $\mathbb F_q$ has degree two, since $g\notin\mathbb F_q$.
Its two distinct roots are $g$ and $g^q$, and hence
\[
X^2-\Tr(g)X+\Nm(g)=(X-g)(X-g^q).
\]
If $x\in\mathbb F_{q^2}$ has the same trace and norm as $g$, then it is
a root of this same quadratic polynomial. Thus $x=g$ or $x=g^q$.
Conversely, Frobenius preserves trace and norm, so both $g$ and $g^q$
have the same trace and norm as $g$. Therefore the set of elements with
these trace and norm values is exactly $\{g,g^q\}$. Setting $\zeta=\nu(g)$, a root of unity of order $n$, we obtain
\[
m:=F_{\Nm(g)}(\Tr(g))=\nu^{-1}(g)+\nu^{-1}(g^q)
=\zeta^{-1}+\zeta\in\mathbb Z.
\]
Since $|\zeta|=1$, we have $|m|\le2$. The equation $\zeta+\zeta^{-1}=m$ is equivalent to $\zeta^2-m\zeta+1=0$. If $m=\pm2$, this equation gives $\zeta=\pm1$, contrary to $n>2$. For the remaining three integers $m$, the polynomial is
\[
X^2-mX+1=\begin{cases}
\Phi_3(X),&m=-1,\\
\Phi_4(X),&m=0,\\
\Phi_6(X),&m=1,
\end{cases}
\]
where $\Phi_d$ denotes the $d$th cyclotomic polynomial. Thus $n\in\{3,4,6\}$.
\end{proof}

\Needspace{9\baselineskip}
\section{Cubic and quartic characters}\label{sec:explicit}
Throughout this section, assume $\omega_\nu=1$. We treat characters of orders $3$ and $4$. For quartic characters, we prove the unit-modulus result for $p=3$ and odd $f$.
\subsection{Cubic characters}
Assume $\operatorname{ord}(\nu)=3$. By Section~\ref{sec:order}, $3\mid q+1$, so $q\equiv2\pmod3$. The cube map is a bijection on $\mathbb F_q$.

\begin{lemma}\label{lem:cubic-maps}
Suppose $q\equiv2\pmod3$ and $\operatorname{ord}(\nu)=3$. Fix $a\in\mathbb F_q^\times$ and put $B=-a^{-1}$. Define
\[
D_B=(\mathbb F_q^\times\times\{0\})\cup(T_B\times\{1\}).
\]
The maps
\[
\begin{aligned}
\pi &:D_B\longrightarrow\mathbb F_q, & \pi(y,i)&=y+B/y,\\
f_a &:D_B\longrightarrow D_B, & f_a(y,i)&=(ay^3,i)
\end{aligned}
\]
satisfy the following properties:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item $\#\pi^{-1}(v)=2$ for every $v\in\mathbb F_q$.
\item The map $f_a$ preserves both components of $D_B$, and its restriction to $\mathbb F_q^\times\times\{0\}$ is a bijection. For $z\in T_B$,
\[
\# f_a^{-1}((z,1))=1+\nu(z)+\nu^{-1}(z).
\]
\item For every $(y,i)\in D_B$,
\[
\pi(f_a(y,i))=a\pi(y,i)^3+3\pi(y,i).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
For $(y,0)\in D_B$, we have $\pi(y,0)\in\mathbb F_q$.
For $(y,1)\in D_B$, the relation $y^q=B/y$ gives $\pi(y,1)=\Tr(y)$.
Since $y\ne0$, the equation $\pi(y,i)=v$ is equivalent to
\[
y^2-vy+B=0.
\]
If the quadratic has two distinct roots $y_1,y_2\in\mathbb F_q$,
neither lies in $T_B$: otherwise $y_j^2=\Nm(y_j)=B$ would force the
roots to coincide. In this case,
\[
\pi^{-1}(v)=\{(y_1,0),(y_2,0)\}.
\]
If the quadratic is irreducible over $\mathbb F_q$, its roots are $y$
and $y^q$. Their product is $B$, so both lie in $T_B$ and neither
lies in $\mathbb F_q$. Hence
\[
\pi^{-1}(v)=\{(y,1),(y^q,1)\}.
\]
If the quadratic has a repeated root $y$, then $y\in\mathbb F_q^\times$
and $y^2=B$, so $y\in T_B$ as well. In this case,
\[
\pi^{-1}(v)=\{(y,0),(y,1)\}.
\]
Thus $\#\pi^{-1}(v)=2$ in all three cases.

\noindent\textit{(ii).}
The map $f_a$ takes $\mathbb F_q^\times\times\{0\}$ into itself, while for $y\in T_B$,
\[
\Nm(ay^3)=a^2\Nm(y)^3=a^2B^3=(aB)^2B=B.
\]
Thus $f_a$ also maps $T_B\times\{1\}$ into itself. Since $\gcd(3,q-1)=1$,
cubing is bijective on $\mathbb F_q^\times$, so the restriction of $f_a$
to $\mathbb F_q^\times\times\{0\}$ is bijective.
For $z\in T_B$, we have
\[
f_a^{-1}((z,1))=\{(y,1):y\in T_B,\ ay^3=z\}.
\]
The identity $\ker\nu=(\mathbb F_{q^2}^\times)^3$
gives
\[
\exists\,y\in\mathbb F_{q^2}^\times:\ ay^3=z
\quad\Longleftrightarrow\quad \nu(z/a)=1
\quad\Longleftrightarrow\quad \nu(z)=1,
\]
where the last equivalence uses $\nu(a)=1$. In that case there are
exactly three solutions, since $3\mid q^2-1$. Taking norms gives
\[
\Nm(y)^3=B/a^2=B^3.
\]
As cubing is bijective on $\mathbb F_q^\times$, all three solutions
lie in $T_B$. The expression $1+\nu(z)+\nu^{-1}(z)$ is $3$ when
$\nu(z)=1$ and $0$ otherwise, proving the asserted count.

\noindent\textit{(iii).}
Since $aB=-1$, we have $B/a=aB^3$. Using the identity
$Y^3+Z^3=(Y+Z)^3-3YZ(Y+Z)$, we obtain
\[
\begin{aligned}
\pi(f_a(y,i))
&=\pi(ay^3,i)\\
&=ay^3+\frac{B}{ay^3}\\
&=a\left(y^3+\left(\frac By\right)^3\right)\\
&=a\left(\pi(y,i)^3-3B\pi(y,i)\right)\\
&=a\pi(y,i)^3+3\pi(y,i).
\end{aligned}
\]
\end{proof}

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:cubic-sum}
Suppose $q\equiv2\pmod3$ and $\operatorname{ord}(\nu)=3$. For every $a\in \mathbb F_q$,
\[
b_\nu(a)=-q^{-1}\sum_{v\in \mathbb F_q}\psi(av^3+3v).
\]
\end{lemma}
\begin{proof}
Since $p\ne3$, additive orthogonality gives
$\sum_{v\in\mathbb F_q}\psi(3v)=0=b_\nu(0)$. Fix $a\ne0$, put
$B=-a^{-1}$, and use the notation of Lemma~\ref{lem:cubic-maps}.
By parts (i) and (iii) of that lemma,
\[
\begin{aligned}
\sum_{(y,i)\in D_B}\psi(\pi(f_a(y,i)))
&=\sum_{(y,i)\in D_B}\psi(a\pi(y,i)^3+3\pi(y,i))\\
&=2\sum_{v\in\mathbb F_q}\psi(av^3+3v).
\end{aligned}
\]
Alternatively, grouping the same sum by $(z,j)=f_a(y,i)$ and using
part (ii), we obtain
\begin{align*}
\sum_{(y,i)\in D_B}\psi(\pi(f_a(y,i)))
&=\sum_{z\in\mathbb F_q^\times}\psi(\pi(z,0))\\
&\quad+\sum_{z\in T_B}(1+\nu(z)+\nu^{-1}(z))\psi(\pi(z,1))\\
&=\sum_{(z,j)\in D_B}\psi(\pi(z,j))\\
&\quad+\sum_{z\in T_B}(\nu(z)+\nu^{-1}(z))\psi(\Tr(z))\\
&=2\sum_{w\in\mathbb F_q}\psi(w)
  +2\sum_{z\in T_B}\nu^{-1}(z)\Psi(z)\\
&=-2qb_\nu(a).
\end{align*}
For the third equality, part (i) evaluates the first sum, while
$z\mapsto z^q$ permutes $T_B$ and preserves $\Psi(z)$. Since
$\nu^q=\nu^{-1}$, it also gives
\[
\sum_{z\in T_B}\nu(z)\Psi(z)
=\sum_{z\in T_B}\nu^{-1}(z)\Psi(z).
\]
The last equality follows from additive orthogonality and \eqref{eq:fibre}.
Comparing the two evaluations and dividing by $2$ in $\mathbb C$ gives the result.
\end{proof}
For $p>3$, the formula of Lemma~\ref{lem:cubic-sum} also follows by scaling the variable in \cite[Proposition 2.1(2)]{Zhang}.
Since $\gcd(3,q-1)=1$, write $s^{1/3}$ for the unique cube root of $s\in \mathbb F_q$.

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:cubic}
Suppose $q\equiv2\pmod3$ and $\operatorname{ord}(\nu)=3$. Then, for every $s\in \mathbb F_q$,
\[
\widehat b_\nu(s)=-\psi(3s^{1/3}).
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:cubic-sum} and additive orthogonality,
\[
\begin{aligned}
\widehat b_\nu(s)&=\sum_{a\in \mathbb F_q}b_\nu(a)\psi(-as)\\
&=-\frac1q\sum_{a\in \mathbb F_q}\left(\sum_{v\in \mathbb F_q}\psi(av^3+3v)\right)\psi(-as)\\
&=-\frac1q\sum_{v\in \mathbb F_q}\psi(3v)\sum_{a\in \mathbb F_q}\psi(a(v^3-s))\\
&=-\sum_{v^3=s}\psi(3v)\\
&=-\psi(3s^{1/3}).
\end{aligned}
\]
Here the inner sum is $q$ if $v^3=s$ and $0$ otherwise, by additive orthogonality. Cubing is bijective on $\mathbb F_q^\times$ and fixes zero, so $v=s^{1/3}$ is the unique remaining term.
\end{proof}
\subsection{Quartic characters}
Assume $\operatorname{ord}(\nu)=4$. By Section~\ref{sec:order}, $4\mid q+1$, so $q\equiv3\pmod4$. Let $\eta$ be the quadratic character of $\mathbb F_q^\times$, extended by $\eta(0)=0$. Put
\[
G=G_{\mathbb F_q}(\eta)=\sum_{t\in \mathbb F_q^\times}\eta(t)\psi(t).
\]
Let $\eta_1$ be the quadratic character of $T_1$. For $v\in T_1$, we have $v^q=v^{-1}$ and $\eta_1(v)=v^{(q+1)/2}$, with the signs identified in $\mathbb C$. We use sums over the elements $v\in T_1$ satisfying
$v+v^{-1}=w$.
\begin{lemma}\label{lem:quartic-fibre}
Suppose $q\equiv3\pmod4$. The following statements hold:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item For every $w\in\mathbb F_q$,
\[
\#\{v\in T_1:v+v^{-1}=w\}=1-\eta(w^2-4).
\]
\item If $w\in\mathbb F_q\setminus\{-2\}$ and $v\in T_1$ satisfies $v+v^{-1}=w$, then
\[
\eta_1(v)=\eta(w+2).
\]
\item For every $w\in\mathbb F_q$,
\[
\sum_{\substack{v\in T_1\\v+v^{-1}=w}}\eta_1(v)=\eta(w+2)-\eta(w-2).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
Since $v\ne0$, we have
\[
v+v^{-1}=w\quad\Longleftrightarrow\quad v^2-wv+1=0.
\]
The characteristic is odd, and the discriminant of this quadratic is $w^2-4$.
If $w=2$ or $w=-2$, the quadratic is $(v-1)^2$ or $(v+1)^2$, respectively. Its unique root is $1$ or $-1$, both of which belong to $T_1$ since $\Nm(\pm1)=1$. Thus the number of solutions in $T_1$ is $1=1-\eta(0)$.

Suppose now that $w\ne\pm2$. If $w^2-4$ is a square, the quadratic has two distinct roots in $\mathbb F_q^\times$. Neither root lies in $T_1$: indeed, for $v\in\mathbb F_q^\times$,
\[
v\in T_1\quad\Longleftrightarrow\quad v^{q+1}=v^2=1
\quad\Longleftrightarrow\quad v\in\{1,-1\}.
\]
But $v=\pm1$ would give $w=\pm2$. If $w^2-4$ is a nonsquare, the quadratic is irreducible over $\mathbb F_q$. Its two distinct roots in $\mathbb F_{q^2}$ are $v$ and $v^q$. Their product is $1$, so
\[
\Nm(v)=vv^q=1,\qquad \Nm(v^q)=\Nm(v)=1.
\]
Both roots therefore lie in $T_1$. Combining the three cases, we obtain
\[
\#\{v\in T_1:v+v^{-1}=w\}
=\begin{cases}
1,&w^2-4=0,\\
0,&\eta(w^2-4)=1,\\
2,&\eta(w^2-4)=-1
\end{cases}
=1-\eta(w^2-4).
\]

\noindent\textit{(ii).}
Let $v\in T_1$ satisfy $v+v^{-1}=w\ne-2$. Then $v\ne-1$ and $v^q=v^{-1}$. We have
\[
w+2=v+v^{-1}+2=\frac{(1+v)^2}{v},
\]
and, since $1+v\ne0$,
\[
(1+v)^{q-1}
=\frac{(1+v)^q}{1+v}
=\frac{1+v^q}{1+v}
=\frac{1+v^{-1}}{1+v}=v^{-1}.
\]
As $w+2\in\mathbb F_q^\times$, the formula for the quadratic character gives, with the signs in the finite fields and $\mathbb C$ identified,
\[
\begin{aligned}
\eta(w+2)
&=(w+2)^{(q-1)/2}\\
&=\left(\frac{(1+v)^2}{v}\right)^{(q-1)/2}\\
&=(1+v)^{q-1}v^{-(q-1)/2}\\
&=v^{-1}v^{-(q-1)/2}\\
&=v^{-(q+1)/2}\\
&=v^{(q+1)/2}=\eta_1(v).
\end{aligned}
\]
The penultimate equality uses $v^{q+1}=1$.

\noindent\textit{(iii).}
If $w\ne-2$, part (ii) shows that every summand equals $\eta(w+2)$, and part (i) gives the number of summands. Since $w+2\ne0$, we have $\eta(w+2)^2=1$. Using $w^2-4=(w+2)(w-2)$ and the multiplicativity of $\eta$, including its extension at zero, we obtain
\[
\begin{aligned}
\sum_{\substack{v\in T_1\\v+v^{-1}=w}}\eta_1(v)
&=\eta(w+2)\#\{v\in T_1:v+v^{-1}=w\}\\
&=\eta(w+2)(1-\eta(w^2-4))\\
&=\eta(w+2)-\eta(w+2)^2\eta(w-2)\\
&=\eta(w+2)-\eta(w-2).
\end{aligned}
\]
This also covers $w=2$. If $w=-2$, the only solution is $v=-1$, and since $q\equiv3\pmod4$,
\[
\eta_1(-1)=(-1)^{(q+1)/2}=1,
\qquad \eta(-1)=(-1)^{(q-1)/2}=-1.
\]
As $4=2^2\ne0$, we have $\eta(4)=1$, and hence
\[
\eta(w+2)-\eta(w-2)=\eta(0)-\eta(-4)
=-\eta(-1)\eta(4)=1.
\]
Thus the identity also holds for $w=-2$.
\end{proof}
\Needspace{12\baselineskip}
\begin{lemma}\label{lem:quartic-sum}
Suppose $q\equiv3\pmod4$ and $\operatorname{ord}(\nu)=4$. Then the following statements hold:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item If $a\in\mathbb F_q^\times$ and $-a^{-1}$ is a nonsquare, then $b_\nu(a)=0$.
\item For every $t\in\mathbb F_q^\times$,
\begin{equation}\label{eq:quartic-fibre-value}
b_\nu(-t^{-2})=-q^{-1}G\eta(t)\bigl(\psi(-2t)-\psi(2t)\bigr).
\end{equation}
\item For every $s\in\mathbb F_q$,
\begin{equation}\label{eq:quartic-fourier}
\widehat b_\nu(s)=-\frac Gq\sum_{t\ne0}\eta(t)\psi(s/t^2-2t).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
Fix $a\in\mathbb F_q^\times$ and put $B=-a^{-1}$.
Since the norm is surjective, $\eta\circ\Nm$ is a nontrivial quadratic
character of $\mathbb F_{q^2}^\times$. The character $\nu^2$ also has
order two, and the multiplicative group is cyclic. By uniqueness of
its quadratic character,
\[
\nu^2=\eta\circ\Nm.
\]
Consequently, if $B$ is a nonsquare, then for every $x\in T_B$,
\[
\nu(x)^2=\eta(\Nm(x))=\eta(B)=-1,
\qquad
\nu(x)+\nu^{-1}(x)=0.
\]
Since $\omega_\nu=1$, Section~\ref{sec:order} gives $\nu^q=\nu^{-1}$.
The substitution $x\mapsto x^q$ permutes $T_B$, and $\Tr(x^q)=\Tr(x)$.
Hence
\[
\begin{aligned}
\sum_{x\in T_B}\nu(x)\Psi(x)
&=\sum_{x\in T_B}\nu(x^q)\Psi(x^q)\\
&=\sum_{x\in T_B}\nu^{-1}(x)\Psi(x).
\end{aligned}
\]
Using this equality to average the two character sums in
\eqref{eq:fibre}, we obtain
\[
\begin{aligned}
-qb_\nu(a)
&=\sum_{x\in T_B}\nu^{-1}(x)\Psi(x)\\
&=\frac12\sum_{x\in T_B}\bigl(\nu^{-1}(x)+\nu(x)\bigr)\Psi(x)\\
&=0.
\end{aligned}
\]
This proves (i).

\noindent\textit{(ii).}
Fix $t\in\mathbb F_q^\times$ and take $a=-t^{-2}$, so $B=-a^{-1}=t^2$.
Since $\Nm(t)=t^2$, the substitution $x=tv$ gives
\[
\Nm(x)=t^2\Nm(v)=t^2
\quad\Longleftrightarrow\quad \Nm(v)=1.
\]
Thus multiplication by $t$ maps $T_1$ bijectively onto $T_{t^2}$.
For $v\in T_1$, we have $v^q=v^{-1}$, and therefore
\[
\Tr(tv)=tv+t^qv^q=t(v+v^{-1}).
\]
Let $g$ be a generator of $\mathbb F_{q^2}^\times$. Then $g^{q-1}$
generates $T_1$, and, since $q-1\equiv2\pmod4$ and $\nu(g)$ has order four,
\[
\nu(g^{q-1})=\nu(g)^{q-1}=\nu(g)^2=-1.
\]
It follows that $\nu|_{T_1}=\eta_1$. Also, $\nu(t)=1$ because
$\omega_\nu=1$. In particular,
\[
\nu^{-1}(tv)=\nu^{-1}(t)\nu^{-1}(v)=\eta_1(v).
\]
Substituting $x=tv$ into \eqref{eq:fibre} and then grouping terms by
$w=v+v^{-1}$ gives
\begin{align*}
-qb_\nu(-t^{-2})
&=\sum_{x\in T_{t^2}}\nu^{-1}(x)\Psi(x)\\
&=\sum_{v\in T_1}\nu^{-1}(tv)\psi(\Tr(tv))\\
&=\sum_{v\in T_1}\eta_1(v)\psi(t(v+v^{-1}))\\
&=\sum_{w\in\mathbb F_q}\psi(tw)
  \sum_{\substack{v\in T_1\\v+v^{-1}=w}}\eta_1(v)\\
&=\sum_{w\in\mathbb F_q}\bigl(\eta(w+2)-\eta(w-2)\bigr)\psi(tw),
\end{align*}
where the last equality follows from Lemma~\ref{lem:quartic-fibre}.

For $c\in\mathbb F_q$, the substitution $z=t(w+c)$ is a bijection of
$\mathbb F_q$, with $w=t^{-1}z-c$. Since $\eta(t^{-1})=\eta(t)$,
we have
\begin{align*}
\sum_{w\in\mathbb F_q}\eta(w+c)\psi(tw)
&=\sum_{z\in\mathbb F_q}\eta(t^{-1}z)\psi(z-tc)\\
&=\eta(t)\psi(-tc)\sum_{z\in\mathbb F_q}\eta(z)\psi(z)\\
&=G\eta(t)\psi(-tc),
\end{align*}
where the term $z=0$ is zero because $\eta(0)=0$.
Taking $c=2$ and $c=-2$ gives
\[
\begin{aligned}
-qb_\nu(-t^{-2})
&=\sum_{w\in\mathbb F_q}\eta(w+2)\psi(tw)
 -\sum_{w\in\mathbb F_q}\eta(w-2)\psi(tw)\\
&=G\eta(t)\psi(-2t)-G\eta(t)\psi(2t)\\
&=G\eta(t)\bigl(\psi(-2t)-\psi(2t)\bigr).
\end{aligned}
\]
Dividing by $-q$ proves \eqref{eq:quartic-fibre-value}.

\noindent\textit{(iii).}
By (i) and $b_\nu(0)=0$, only the nonzero $a$ for which $-a^{-1}$ is
a square can contribute to the Fourier transform. For such $a$,
\[
a=-t^{-2}\quad\Longleftrightarrow\quad t^2=-a^{-1}.
\]
The latter equation has exactly two solutions, $t$ and $-t$, in
$\mathbb F_q^\times$. Thus $t\mapsto-t^{-2}$ is two-to-one onto the
set of these values of $a$. By the definition of the Fourier transform,
\begin{align*}
\widehat b_\nu(s)
&=\sum_{a\in\mathbb F_q}b_\nu(a)\psi(-as)\\
&=\sum_{\substack{a\in\mathbb F_q^\times\\\eta(-a^{-1})=1}}
  b_\nu(a)\psi(-as)\\
&=\frac12\sum_{t\in\mathbb F_q^\times}
  b_\nu(-t^{-2})\psi(s/t^2)\\
&=-\frac{G}{2q}\sum_{t\in\mathbb F_q^\times}
  \eta(t)\bigl(\psi(-2t)-\psi(2t)\bigr)\psi(s/t^2)\\
&=-\frac{G}{2q}\sum_{t\in\mathbb F_q^\times}
  \eta(t)\bigl(\psi(s/t^2-2t)-\psi(s/t^2+2t)\bigr),
\end{align*}
where the fourth equality uses (ii), and the last uses the additivity
of $\psi$. Since $q\equiv3\pmod4$, we have $\eta(-1)=-1$.
Making the substitution $t=-u$ in the sum with $+2t$ gives
\begin{align*}
\sum_{t\ne0}\eta(t)\psi(s/t^2+2t)
&=\sum_{u\ne0}\eta(-u)\psi(s/u^2-2u)\\
&=-\sum_{u\ne0}\eta(u)\psi(s/u^2-2u).
\end{align*}
Substituting this equality into the preceding Fourier expression yields
\[
\begin{aligned}
\widehat b_\nu(s)
&=-\frac{G}{2q}\left(
  \sum_{t\ne0}\eta(t)\psi(s/t^2-2t)
  +\sum_{t\ne0}\eta(t)\psi(s/t^2-2t)\right)\\
&=-\frac Gq\sum_{t\ne0}\eta(t)\psi(s/t^2-2t).
\end{aligned}
\]
This proves \eqref{eq:quartic-fourier}.
\end{proof}

For later use, we record the quadratic Gauss-sum identity. For
$c\in\mathbb F_q^\times$, the equation $w^2=z$ has $1+\eta(z)$
solutions. Therefore
\begin{align*}
\sum_{w\in\mathbb F_q}\psi(cw^2)
&=\sum_{z\in\mathbb F_q}(1+\eta(z))\psi(cz)\\
&=\sum_{z\in\mathbb F_q}\psi(cz)
  +\sum_{z\in\mathbb F_q}\eta(z)\psi(cz)\\
&=\eta(c)G.
\end{align*}
The first sum in the last line vanishes by additive orthogonality;
in the second, the substitution $t=cz$ gives the factor $\eta(c)$.
Completing the square,
\[
cw^2+dw=c\left(w+\frac{d}{2c}\right)^2-\frac{d^2}{4c},
\]
and translating the summation variable yields
\begin{equation}\label{eq:quadratic-completion}
\sum_{w\in\mathbb F_q}\psi(cw^2+dw)
=\eta(c)G\psi\left(-\frac{d^2}{4c}\right),
\qquad c\ne0,\ d\in\mathbb F_q.
\end{equation}

\Needspace{10\baselineskip}
In characteristic three, we apply \eqref{eq:quadratic-completion} twice to the formula \eqref{eq:quartic-fourier} of Lemma~\ref{lem:quartic-sum} to obtain the formula in the theorem below.
\begin{theorem}\label{thm:quartic-char3}
Suppose $p=3$, $f$ is odd and $\operatorname{ord}(\nu)=4$. Then $\widehat b_\nu(0)=1$ and, for $s\ne0$,
\[
\widehat b_\nu(s)=\frac{\eta(s)G}{q}\sum_{w\in \mathbb F_q}\psi(w-w^4/s).
\]
\end{theorem}
\begin{proof}
In characteristic three, $4=1$ and $-2=1$. Taking $(c,d)=(-u,1)$ in \eqref{eq:quadratic-completion}, for $u\ne0$ we obtain
\[
\sum_{w\in\mathbb F_q}\psi(w-uw^2)
=\eta(-u)G\psi(1/(4u))=-\eta(u)G\psi(1/u).
\]
In \eqref{eq:quartic-fourier}, make the substitution $t=u^{-1}$.
Then $t^{-2}=u^2$ and, in characteristic three, $-2=1$; also
$\eta(t)=\eta(u^{-1})=\eta(u)$. Thus
\[
\widehat b_\nu(s)
=-\frac Gq\sum_{u\in\mathbb F_q^\times}
\eta(u)\psi(su^2+u^{-1}).
\]
By \eqref{eq:quadratic-completion} with $c=-u$ and $d=1$,
$-G\eta(u)\psi(1/u)=\sum_{w\in\mathbb F_q}\psi(w-uw^2)$.
Substituting this expression into the preceding sum, we obtain
\[
\begin{aligned}
\widehat b_\nu(s)
&=\frac1q\sum_{u\in\mathbb F_q^\times}
  \sum_{w\in\mathbb F_q}\psi(su^2+w-uw^2)\\
&=\frac1q\sum_{w\in\mathbb F_q}\psi(w)
  \sum_{u\in\mathbb F_q^\times}\psi(su^2-uw^2).
\end{aligned}
\]
We may include $u=0$ in the inner sum, because the added contribution is
$q^{-1}\sum_{w\in\mathbb F_q}\psi(w)=0$ by nontriviality of $\psi$. For $s=0$, additive orthogonality gives
\[
\sum_{u\in\mathbb F_q}\psi(-uw^2)=q\delta_{w,0},
\qquad \widehat b_\nu(0)=q^{-1}\cdot q\psi(0)=1.
\]

For $s\ne0$, apply \eqref{eq:quadratic-completion} again, now with $(c,d)=(s,-w^2)$ and summation variable $u$. Since $4=1$,
\[
\sum_{u\in\mathbb F_q}\psi(su^2-uw^2)
=\eta(s)G\psi(-w^4/(4s))=\eta(s)G\psi(-w^4/s).
\]
Substituting this expression gives
\[
\widehat b_\nu(s)=\frac{\eta(s)G}{q}\sum_{w\in\mathbb F_q}\psi(w-w^4/s),
\]
as required.
\end{proof}
\Needspace{8\baselineskip}
\begin{corollary}\label{cor:quartic}
Suppose $p=3$, $f$ is odd and $\operatorname{ord}(\nu)=4$. Then
\[
|\widehat b_\nu(s)|=1\qquad(s\in \mathbb F_q).
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:quartic-char3} settles $s=0$. For $s\ne0$, write $S=\sum_{w\in\mathbb F_q}\psi(w-w^4/s)$. By that theorem and $|G|^2=q$,
\[
|\widehat b_\nu(s)|^2=\frac{|S|^2}{q}.
\]
It remains to compute $|S|^2$. In characteristic three, expanding $(w+h)^4$ and using $4=1$ and
$6=0$ gives
\[
(w+h)^4-w^4=hw^3+h^3w+h^4.
\]
Put $L_h(w)=hw^3+h^3w$. This is an additive map in $w$, since
$(w+z)^3=w^3+z^3$ in characteristic three. If $h\ne0$, then
\[
L_h(w)=hw(w^2+h^2).
\]
The element $-1$ is a nonsquare because $q\equiv3\pmod4$; hence
$w^2=-h^2$ has no solution with $w\ne0$. It follows that
$\ker L_h=\{0\}$. An injective map from the finite set $\mathbb F_q$
to itself is bijective, so
\[
\sum_{w\in\mathbb F_q}\psi(-L_h(w)/s)
=\sum_{z\in\mathbb F_q}\psi(-z/s)=0
\qquad(h\ne0).
\]
For $h=0$, we have $L_0(w)=0$ for all $w$, and the same sum equals $q$.

To compute $|S|^2$, expand the product with its complex conjugate:
\[
|S|^2=\sum_{x,w\in\mathbb F_q}
\psi\left(x-w-\frac{x^4-w^4}{s}\right),
\]
where we used $\overline{\psi(z)}=\psi(-z)$. Now set $h=x-w$,
so that $x=w+h$. The map $(x,w)\mapsto(h,w)$ is a bijection, with
inverse $(h,w)\mapsto(w+h,w)$. The displayed expansion of
$(w+h)^4-w^4$ therefore gives
\[
\begin{aligned}
|S|^2
&=\sum_{h,w\in\mathbb F_q}
  \psi\left(h-\frac{hw^3+h^3w+h^4}{s}\right)\\
&=\sum_{h\in\mathbb F_q}\psi(h-h^4/s)
  \sum_{w\in\mathbb F_q}\psi(-L_h(w)/s)\\
&=q.
\end{aligned}
\]
Only $h=0$ contributes, and its outer factor is $\psi(0)=1$. Thus $|\widehat b_\nu(s)|^2=1$. For related Weil-sum evaluations, see \cite{Coulter}.
\end{proof}

\Needspace{10\baselineskip}
\section{Proof of Main Theorem 1}\label{sec:exclude}
Throughout this section, assume $\omega_\nu=1$. Put $n=\operatorname{ord}(\nu)$ and $M=q^2-1$. Under the orthogonality assumption, Section~\ref{sec:order} gives $n\mid q+1$ and $n\in\{3,4,6\}$.

\Needspace{15\baselineskip}
\begin{lemma}\label{lem:nonzero}
Suppose $n\in\{4,6\}$, $n\mid q+1$, and $(n,p)\ne(4,3)$. Put
\[
t=(p+1)/n,\qquad u=(q+1)/n,\qquad
R_f=1+p+\cdots+p^{f-1},\qquad r=2tR_f.
\]
The following statements hold for the coefficients defined in \eqref{eq:coefficients-cr}:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item We have $n\mid p+1$, $f$ is odd, and
\[
c_r(M/n)=\sum_{l=u}^{r-u}(-1)^l
 \binom r{l-u}\binom r{l+u}\binom rl
 \quad\text{in }\mathbb F_p.
\]
\item Exactly one summand in (i) is nonzero modulo $p$, namely the one with $l=tR_f$.
\item We have
\[
c_r(M/n)=(-1)^{tf}\binom{2t}{t}^{f}\ne0\qquad\text{in }\mathbb F_p.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
Since $n\mid p^f+1$, we have $p\nmid n$. For $n=4,6$, the group $(\mathbb Z/n\mathbb Z)^\times$ consists of $1$ and $-1$. Thus $p^f\equiv-1\pmod n$ forces $p\equiv-1\pmod n$ and $f$ odd. In particular, $t$ is an integer. The hypotheses give $p\ge7$ if $n=4$ and $p\ge5$ if $n=6$. Hence
\[
3t=\frac{3(p+1)}n<p,\qquad
(n-1)(p-1)-2(p+1)=(n-3)p-(n+1)>0.
\]
Using $R_f=(q-1)/(p-1)$, we obtain the bounds
\begin{align*}
r&=\frac{2(p+1)(q-1)}{n(p-1)}
 <\frac{(n-1)(q-1)}n
 =q-u-\frac{n-2}{n}<q-u,\\
r(q+1)&<\frac{(n-1)M}{n}=M-M/n.
\end{align*}

Expanding the three factors of $P_q(X)^r$ gives
\[
c_r(M/n)=\sum_{\substack{0\le i,j,l\le r\\
 (i-l)+q(j-l)\equiv M/n\; (\mathrm{mod}\,M)}}
 (-1)^{i+j+l}\binom ri\binom rj\binom rl.
\]
The exponent $E=(i-l)+q(j-l)$ satisfies $|E|\le r(q+1)<M-M/n$. Every integer congruent to $M/n$ modulo $M$, other than $M/n$ itself, has absolute value at least $M-M/n$. Thus the congruence is equivalent to $E=M/n=u(q-1)$. Reducing this equality modulo $q$ gives $i-l\equiv-u\pmod q$. As $u\le q/2$ and $|i-l|\le r<q-u$, the only possible representative is $-u$. Substitution then gives
\[
-u+q(j-l)=u(q-1)\quad\Longrightarrow\quad j-l=u.
\]
Conversely, these two difference equations give $E=M/n$. Therefore
\[
(i,j,l)=(l-u,l+u,l),\qquad u\le l\le r-u.
\]
Since $i+j+l=3l$, the coefficient becomes
\[
c_r(M/n)=\sum_{l=u}^{r-u}(-1)^l
 \binom r{l-u}\binom r{l+u}\binom rl
 \quad\text{in }\mathbb F_p.
\]

\noindent\textit{(ii).}
For each index $l$ in (i), set $i=l-u$ and $j=l+u$.
Since $0\le i,j,l\le r<q=p^f$, write
\[
i=\sum_{d=0}^{f-1}i_dp^d,\qquad
j=\sum_{d=0}^{f-1}j_dp^d,\qquad
l=\sum_{d=0}^{f-1}l_dp^d,
\]
where all digits lie in $\{0,\ldots,p-1\}$. All base-$p$ digits of $r$ are $2t$, because $r=2tR_f$ and $2t<p$. By Lucas's theorem \cite[\S2.1]{Mestrovic},
\[
 \binom ri\binom rj\binom rl\equiv
 \prod_{d=0}^{f-1}\binom{2t}{i_d}\binom{2t}{j_d}\binom{2t}{l_d}\pmod p.
\]
The product is nonzero precisely when all three digits lie in $[0,2t]$ at each position $d$. Since $f$ is odd, we have the signed expansion
\[
u=t\frac{p^f+1}{p+1}=t\sum_{d=0}^{f-1}(-1)^dp^d.
\]
Accordingly, $i-l=-u$ and $j-l=u$ are equivalent to
\[
\sum_{d=0}^{f-1}(i_d-l_d+(-1)^dt)p^d=0,\qquad
\sum_{d=0}^{f-1}(j_d-l_d-(-1)^dt)p^d=0.
\]
For a nonzero summand, all three digits lie in $[0,2t]$, so each coefficient in parentheses has absolute value at most $3t<p$.
Reducing the two equalities modulo $p$ gives
\[
i_0-l_0+t\equiv0,\qquad j_0-l_0-t\equiv0\pmod p.
\]
Both expressions have absolute value less than $p$, so they are zero as integers. Removing these zero terms and dividing the two equalities by $p$, we obtain the same argument at the next digit. Repeating through all $f$ digits gives
\[
i_d=l_d-(-1)^dt,\qquad j_d=l_d+(-1)^dt.
\]
At every digit position, one of $i_d,j_d$ equals $l_d-t$ and the other equals $l_d+t$. The bounds $0\le l_d-t$ and $l_d+t\le2t$ force $l_d=t$. Consequently,
\[
(i_d,j_d,l_d)=\begin{cases}
(0,2t,t),&d\text{ even},\\
(2t,0,t),&d\text{ odd}.
\end{cases}
\]
Conversely, these digits satisfy all the digit bounds and the two difference equations, so they define an admissible triple with nonzero product modulo $p$. In particular,
\[
l=tR_f,\qquad i=tR_f-u,\qquad j=tR_f+u.
\]
This proves existence and uniqueness of the nonzero term.

\noindent\textit{(iii).}
For the above triple, Lucas's theorem gives
\[
\binom ri\equiv\binom rj\equiv1,\qquad
\binom rl\equiv\binom{2t}{t}^{f}\pmod p.
\]
Since $p$ is odd, $R_f=1+p+\cdots+p^{f-1}\equiv f\pmod2$. Hence $(-1)^l=(-1)^{tf}$, and the single summand yields
\[
c_r(M/n)=(-1)^{tf}\binom{2t}{t}^{f}\ne0\quad\text{in }\mathbb F_p.
\]
Indeed, $2t<p$ implies
\[
\binom{2t}{t}=\frac{(2t)!}{(t!)^2}\not\equiv0\pmod p,
\]
since both factorials are prime to $p$.
\end{proof}

\Needspace{5\baselineskip}
\begin{proof}[Proof of Main Theorem~\ref{thm:main1}]
Proposition~\ref{prop:additive-criterion} establishes $(\mathrm{i})\Longleftrightarrow(\mathrm{ii})\Longleftrightarrow(\mathrm{iii})$. It remains to prove $(\mathrm{i})\Rightarrow(\mathrm{iv})$ and $(\mathrm{iv})\Rightarrow(\mathrm{iii})$.

\noindent\textit{$(\mathrm{i})\Rightarrow(\mathrm{iv})$.} Suppose (i) holds. Theorem~\ref{thm:order} gives $n\in\{3,4,6\}$. By Corollary~\ref{cor:vanish}, $c_r(M/n)=0$ for every $r\ge1$. Since $n\mid q+1$, Lemma~\ref{lem:nonzero} supplies an $r$ with $c_r(M/n)\ne0$ if $n=6$, or if $n=4$ and $p\ne3$. Both possibilities are therefore excluded. If $n=3$, then $q\equiv2\pmod3$. If $n=4$ and $p=3$, then $3^f\equiv-1\pmod4$ forces $f$ to be odd. This proves (iv).

\noindent\textit{$(\mathrm{iv})\Rightarrow(\mathrm{iii})$.} Suppose (iv) holds. If $n=3$, Theorem~\ref{thm:cubic} gives $\widehat b_\nu(s)=-\psi(3s^{1/3})$, whose absolute value is one. If $n=4$, Corollary~\ref{cor:quartic} gives $|\widehat b_\nu(s)|=1$. Hence in both cases $|\widehat b_\nu(s)|=1$ for every $s\in \mathbb F_q$, proving (iii).
\end{proof}

\Needspace{7\baselineskip}
\section{Failure of Orthogonality for Nontrivial Central Characters}\label{sec:central}
Throughout this section, assume that $\nu$ is regular and that $\omega_\nu\ne1$. Put $n=\operatorname{ord}(\nu)$ and $M=q^2-1$.

\subsection{Exponents of a fixed character order}
For each positive divisor $d$ of $M$, define the set of exponents
\[
\mathcal E_d=\{k\in\mathbb Z/M\mathbb Z:\gcd(k,M)=d\}.
\]
The gcd is independent of the representative of $k$. We use integer representatives when taking gcds or writing an exponent in base $q$.
Let $g$ be a generator of $\mathbb F_{q^2}^\times$. The element $g^{-k}$ has order $n$ if and only if $k\in\mathcal E_{M/n}$.

\begin{lemma}\label{lem:orbit-vanish}
If the equivalent conditions of Theorem~\ref{thm:criterion} hold, then
\[
c_r(k)=0\qquad(r\ge1,\ 0\le k<M,\ \gcd(k,M)=M/n).
\]
\end{lemma}
\begin{proof}
Put $d=M/n$ and fix $k\in\mathcal E_d$. As in the proof of Corollary~\ref{cor:vanish}, the element $g^{-k}$
has exact order $n$. Since $p\nmid n$, the separability argument there
shows that $g^{-k}$ is a root of the reduction of $\Phi_n$ modulo $p$.
Thus evaluation at $g^{-k}$ defines a ring homomorphism
\[
\varphi_k:\mathbb Z[\nu(g)]=\mathbb Z[\zeta_n]
\longrightarrow\mathbb F_{q^2},
\qquad \nu(g)\longmapsto g^{-k}.
\]
For $u=g^j$, this map sends $\nu(u)=\nu(g)^j$ to
$g^{-kj}=u^{-k}$. Applying it to each fibre sum in condition (3) of
Theorem~\ref{thm:criterion} gives
\[
\begin{aligned}
0&=\sum_{v\in \mathbb F_q^\times}v^r\sum_{P_q(u)=v}u^{-k}\\
 &=\sum_{u\in \mathbb F_{q^2}^\times}u^{-k}P_q(u)^r\\
 &=\sum_{e=0}^{M-1}c_r(e)\sum_{u\in\mathbb F_{q^2}^\times}u^{e-k}\\
 &=M c_r(k)=-c_r(k).
\end{aligned}
\]
\end{proof}

Write $\nu(g)=\zeta_M^e$ for a generator $g$ and a primitive $M$th root $\zeta_M$. Then $d=\gcd(e,M)=M/n$. As $\mathbb F_q^\times=\langle g^{q+1}\rangle$ and $q\pm1\mid M$,
\[
\begin{aligned}
\omega_\nu=1
&\Longleftrightarrow \zeta_M^{e(q+1)}=1
\Longleftrightarrow (q-1)\mid e\\
&\Longleftrightarrow (q-1)\mid d,\\
\nu^q=\nu
&\Longleftrightarrow \zeta_M^{e(q-1)}=1
\Longleftrightarrow (q+1)\mid e\\
&\Longleftrightarrow (q+1)\mid d.
\end{aligned}
\]
For the rest of this section, fix a divisor $d$ of $M$ satisfying
\[
(q-1)\nmid d,\qquad (q+1)\nmid d.
\]
By Lemma~\ref{lem:orbit-vanish}, it suffices to find $k\in\mathcal E_d$ and $r\ge1$ such that $c_r(k)\ne0$. For this purpose, set
\[
\begin{aligned}
 x&=\gcd(d,q-1), & y&=\gcd(d,q+1),\\
 U&=(q-1)/x, & V&=(q+1)/y.
\end{aligned}
\]
Our assumptions on $d$ give $U,V>1$. Moreover,
\[
\gcd(U,V)\mid\gcd(q-1,q+1)=\gcd(q-1,2).
\]
If $q$ is odd, $x$ and $y$ have the same parity, since both are even exactly when $d$ is even.

\subsection{Computing the coefficients \texorpdfstring{$c_r(k)$}{c-r(k)}}\label{sec:coefficient-computation}
We use the coefficients $c_r(k)$ defined in \eqref{eq:coefficients-cr}. For $0\le a<b<q$, we compute $c_r(a+qb)$ by expanding $P_q^r$. Each term in the binomial expansion has exponent $(i-l)+q(j-l)$ for some $0\le i,j,l\le r$. When $1\le r<q-1$, this exponent has absolute value less than $M$. To contribute to $c_r(a+qb)$, it must therefore equal $a+qb$ or $a+qb-M$. Write $u=i-l$ and $v=j-l$, so $|u|,|v|\le r<q-1$. First, suppose $u+qv=a+qb$. Then $u\equiv a\pmod q$, so $u=a$ or $a-q$. The corresponding values of $v$ are $b$ and $b+1$. Next, suppose $u+qv=a+qb-M=(a+1)+q(b-q)$. Then $u=a+1$ or $a+1-q$. The corresponding values of $v$ are $b-q$ and $b+1-q$. Thus the four candidates are
\[
(a,b),\quad(a-q,b+1),\quad(a+1,b-q),\quad(a+1-q,b+1-q).
\]
The second pair gives $v-u=q+1+b-a>q-1$. But $v-u=j-i$ has absolute value at most $r<q-1$, so the second pair is impossible. The remaining pairs are
\begin{equation}\label{eq:difference-pairs}
(a,b),\qquad(a+1,b-q),\qquad(a+1-q,b+1-q).
\end{equation}
For odd $q>7$, we use $r=q-2$. For $p\ge5$, we also use $r=q-3$. For $0\le a<b<q$, put
\[
A=a+b+1,\qquad T=b-a,
\]
and define the polynomials
\[
Q(A,T)=A^2+3(T-1)^2-4,\qquad R(T)=(T-1)(T-2)(T^2+9T-4).
\]
For fixed coordinates $A,T$, we abbreviate $Q(A,T)$ to $Q$.
The quotient $-AQ/24$ in the following lemma is an integer, even when $p=3$.
Indeed, $A+T=2b+1$ is odd, so $A$ and $T$ have opposite parity.
If $A$ is even, then $Q$ is divisible by $4$, so $8\mid AQ$.
If $A$ is odd, then $T$ is even. We have $Q\equiv1+3-4\equiv0\pmod8$.
Again $8\mid AQ$. Also, $Q\equiv A^2-1\pmod3$. If $3\mid A$, then $3\mid AQ$.
If $3\nmid A$, then $A^2\equiv1\pmod3$, so $3\mid Q$.
Thus $24\mid AQ$.

\begin{lemma}\label{lem:local-coefficients}
Let $0\le a<b<q$ and use the notation above. The following statements hold:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item For $m\in\{2,3\}$ with $q>3m-2$, define, for integers $\alpha,\beta$,
\[
S_m(\alpha,\beta)=(-1)^{m-1}\sum_{j=0}^{m-1}
\binom{\alpha+m-1}{m-1-j}\binom{m-1+j}{j}\binom{m-1-\beta}{2m-1+j},
\]
where binomial coefficients with negative upper arguments are interpreted as integer-valued binomial polynomials. Put
\[
D_m=S_m(a,b)+S_m(-b,a-b+1)+S_m(b-a,-a-1).
\]
Then $c_{q-m}(a+qb)\equiv D_m\pmod p$.
\item If $q>4$, then
\[
c_{q-2}(a+qb)\equiv -\frac{AQ}{24}\pmod p,
\]
where the quotient is taken in $\mathbb Z$ before reduction modulo $p$.
\item Suppose $q>7$, $p\ge5$ and $AT\ne0$ in $\mathbb F_p$. If $c_{q-2}(a+qb)=c_{q-3}(a+qb)=0$, then, in $\mathbb F_p$,
\[
Q(A,T)=0,\qquad R(T)=0.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).} Fix $m\in\{2,3\}$ with $q>3m-2$ and put $r=q-m$. For $z\in\mathbb Z$ and $j\ge0$ we use the integer value of the binomial polynomial $\binom zj$, including when $z<0$. Put $\gamma_m(t)=\binom{t+m-1}{m-1}$. For every integer $z$ and $0\le\kappa<q$, comparing coefficients of $Z^\kappa$ in
\[
(1+Z)^{z+q}=(1+Z)^z(1+Z^q)
\quad\text{in }\mathbb F_p[[Z]]
\]
gives
\[
\binom{z+q}{\kappa}\equiv\binom z\kappa\pmod p.
\]
Taking $\kappa=m-1$ and replacing $z$ by $z+m-1$ gives $\gamma_m(z+q)\equiv\gamma_m(z)\pmod p$. By iteration, $\gamma_m$ modulo $p$ depends only on its argument modulo $q$.

In $\mathbb F_p[[X]]$,
\[
(1-X)^r=\frac{1-X^q}{(1-X)^m}
       \equiv\sum_{i=0}^{q-1}\gamma_m(i)X^i\pmod{X^q}.
\]
In particular, $\gamma_m(i)=0$ in $\mathbb F_p$ for $r<i<q$. Expanding the three factors of $P_q^r$, we thus obtain
\[
c_r(a+qb)=\sum_{\substack{0\le i,j,l<q\\
(i-l)+q(j-l)\equiv a+qb\ (\mathrm{mod}\ M)}}\gamma_m(i)\gamma_m(j)\gamma_m(l)
\quad\text{in }\mathbb F_p.
\]
Terms with an index greater than $r$ vanish, so only the pairs in \eqref{eq:difference-pairs} can contribute. Fix such a pair and let $t=\min(i,j,l)$. Write the three indices in nondecreasing order as $t$, $t+\alpha_0$ and $t+\beta_0$, where $0\le\alpha_0\le\beta_0$. Let $\alpha,\beta$ be integer representatives of $\alpha_0,\beta_0$ modulo $q$, respectively. The table gives these representatives and the number $\ell=q-\beta_0$ of possible minima when the indices range from $0$ to $q-1$.
\[
\begin{array}{c|c|c}
(i-l,j-l)&(\alpha,\beta)\pmod q&\ell\\ \hline
(a,b)&(a,b)&q-b\\
(a+1,b-q)&(-b,a-b+1)&b-a-1\\
(a+1-q,b+1-q)&(b-a,-a-1)&a+1
\end{array}
\]
To see the table, the actual shifts from the minimum are $(a,b)$ when $l=t$, $(q-b,q+a-b+1)$ when $j=t$, and $(b-a,q-a-1)$ when $i=t$. In each case $\ell$ is $q$ minus the larger shift. A row with $\ell=0$ contributes zero. Otherwise $t$ runs from $0$ to $\ell-1$, so the contribution is $\sum_{t=0}^{\ell-1}\gamma_m(t)\gamma_m(t+\alpha)\gamma_m(t+\beta)$ modulo $p$. Indeed, replacing a shift by its residue modulo $q$ preserves $\gamma_m$ modulo $p$.

To evaluate this sum, note that the table gives $\ell\equiv-\beta\pmod q$ in each of its three rows:
$q-b\equiv-b$, $b-a-1\equiv-(a-b+1)$, and
$a+1\equiv-(-a-1)$. Hence $t+\beta\equiv t-\ell\pmod q$.
The periodicity of $\gamma_m$ gives $\gamma_m(t+\beta)\equiv\gamma_m(t-\ell)\pmod p$. The identities
\begin{align*}
 \gamma_m(t-\ell)&=(-1)^{m-1}\binom{\ell-1-t}{m-1},\\
 \gamma_m(t+\alpha)&=\sum_{j=0}^{m-1}\binom{\alpha+m-1}{m-1-j}\binom{t}{j},\\
 \gamma_m(t)\binom{t}{j}&=\binom{m-1+j}{j}\binom{t+m-1}{m-1+j}
\end{align*}
follow from the negative-upper-index binomial identity, Vandermonde's identity, and cancellation of factorials, respectively. For the last identity, the common expression is $(t+m-1)!/((m-1)!j!(t-j)!)$ for $t\ge j$, and both sides are zero for $t<j$. Substituting the three identities yields the contribution modulo $p$ as
\begin{align*}
(-1)^{m-1}\sum_{j=0}^{m-1}&\binom{\alpha+m-1}{m-1-j}\binom{m-1+j}{j}\\
&\times\sum_{t=0}^{\ell-1}\binom{t+m-1}{m-1+j}\binom{\ell-1-t}{m-1}.
\end{align*}
Vandermonde's identity gives
\[
\sum_{t=0}^{\ell-1}\binom{t+m-1}{m-1+j}\binom{\ell-1-t}{m-1}
=\binom{\ell+m-1}{2m-1+j}.
\]
Here one may extend the shifted index $t+m-1$ down to zero, as the added terms vanish.
Since $2m-1+j\le3m-2<q$, we may apply the binomial congruence above with
$\kappa=2m-1+j$ and $z=m-1-\beta$, replacing $\ell$ by $-\beta$ in the last
binomial modulo $p$. Thus the contribution of a row with shifts $\alpha,\beta$ is congruent to $S_m(\alpha,\beta)$ modulo $p$. Adding the three rows gives
\[
c_{q-m}(a+qb)\equiv S_m(a,b)+S_m(-b,a-b+1)+S_m(b-a,-a-1)=D_m\pmod p.
\]
\smallskip\noindent\textit{(ii).} For $m=2$, the two terms in $S_m$ give
\begin{align*}
S_2(\alpha,\beta)&=-(\alpha+1)\binom{1-\beta}{3}-2\binom{1-\beta}{4}\\
&=\frac{(\alpha+1)\beta(\beta^2-1)}6-\frac{\beta(\beta^2-1)(\beta+2)}{12}\\
&=\frac{\beta(\beta^2-1)(2\alpha-\beta)}{12}.
\end{align*}
For $D_2$, the three terms give
\begin{align*}
12D_2={}&b(b^2-1)(2a-b)\\
&+(1-T)((1-T)^2-1)(-2b-1+T)\\
&-(a+1)((a+1)^2-1)(2T+a+1).
\end{align*}
Substitute $2a=A-1-T$ and $2b=A-1+T$. Collecting powers of $A$ gives
\[
24D_2=-A^3+A(-3T^2+6T+1)=-AQ.
\]
By (i), $c_{q-2}(a+qb)\equiv D_2=-AQ/24\pmod p$. All computations of $D_2$ take place over $\mathbb Q$ with integer-valued binomial polynomials, before reduction modulo $p$.

\smallskip\noindent\textit{(iii).} For $m=3$, the three terms are
\[
S_3(\alpha,\beta)=\binom{\alpha+2}{2}\binom{2-\beta}{5}+3(\alpha+2)\binom{2-\beta}{6}+6\binom{2-\beta}{7}.
\]
Using the polynomial $W(X)=X(X^2-1)(X^2-4)$, the three binomial polynomials with upper argument $2-\beta$ are $-W(\beta)/120$, $W(\beta)(\beta+3)/720$ and $-W(\beta)(\beta+3)(\beta+4)/5040$, respectively. Thus
\begin{align*}
1680S_3(\alpha,\beta)&=W(\beta)\bigl(-7(\alpha+2)(\alpha+1)+7(\alpha+2)(\beta+3)\\
&\hspace{5em}-2(\beta+3)(\beta+4)\bigr)\\
&=-W(\beta)(7\alpha^2-7\alpha\beta+2\beta^2-4).
\end{align*}
These calculations are identities over $\mathbb Q$ involving integer-valued binomial polynomials; the integer values of $S_m$ are taken before reduction.

For $D_3$, the same substitution in its three terms gives
\begin{align*}
7680D_3={}&A^6-(5T^2+15)A^4\\
&+(-25T^4+80T^3+30T^2-80T+59)A^2\\
&-3T^6+16T^5+25T^4-160T^3+23T^2+144T-45.
\end{align*}
By (i), the vanishing of the two coefficients gives $D_2\equiv D_3\equiv0\pmod p$. Since $24D_2=-AQ$ by (ii) and $A\ne0$ in $\mathbb F_p$, we obtain $Q=0$, or $A^2=4-3(T-1)^2$. Put $w=T-1$. Substituting $A^2=4-3w^2$ and $T=w+1$ into the expression for $7680D_3$ gives
\begin{align*}
0={}&(4-3w^2)^3-5(w^2+2w+4)(4-3w^2)^2\\
&+(-25w^4-20w^3+120w^2+120w+64)(4-3w^2)\\
&-w(w^2-16)(w^2-4)(3w+2)\\
={}&-32w(w^2-1)(w^2+11w+6)\\
={}&-32T(T-1)(T-2)(T^2+9T-4).
\end{align*}
Thus $R(T)=0$ because $32T\ne0$. No division by $7680$ is used, so this argument also applies when $p=5$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Fields of even order and small odd fields}
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:even-or-small}
The following statements hold:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item If $q\in\{3,5,7\}$, then $k=qd$ satisfies $\gcd(k,M)=d$ and $c_d(k)\ne0$.
\item If $q=2^f\ge4$, there exists an integer $k$ with $\gcd(k,M)=d$ such that $c_{q/2-1}(k)=1$ in $\mathbb F_2$.
\end{enumerate}
In particular, if $q$ is even or $q\in\{3,5,7\}$, there exist $r\ge1$ and an integer $k$ with $\gcd(k,M)=d$ such that $c_r(k)\ne0$.
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
For $q=3,5,7$, we list the divisors $d$ of $M=q^2-1$ for which
neither $q-1$ nor $q+1$ divides $d$. The list is obtained by checking
the divisors of $8$, $24$, and $48$, respectively:
\[
\begin{array}{c|c|c}
q&M&d\\ \hline
3&8&1\\
5&24&1,2,3\\
7&48&1,2,3,4
\end{array}
\]
Take $r=d$ and $k=qd$. Since $d\mid M$ and $\gcd(q,M)=1$,
$\gcd(k,M)=\gcd(qd,M)=d$, so $k\in\mathcal E_d$. For any difference pair $(u,v)=(i-l,j-l)$ to contribute, the largest and smallest of $0,u,v$ must differ by at most $r$. For the three pairs in \eqref{eq:difference-pairs} with $a=0$ and $b=d$, these differences are $d,q+1-d,q-1$, respectively. As $d<q-1$, only $(0,d)$ contributes when $2d<q+1$, giving the triple $(i,j,l)=(0,d,0)$. When $2d=q+1$ there is also $(d,0,d-1)$: the difference pair $(1,d-q)$ becomes $(1,1-d)$, so $l=d-1$ is the only value for which $0\le l+1,l+1-d,l\le d$. The first triple has coefficient $(-1)^d$. The second has coefficient
\[
(-1)^{2d-1}\binom dd\binom d0\binom d{d-1}=-d.
\]
Thus
\[
c_d(qd)=
\begin{cases}
(-1)^d,&2d<q+1,\\
(-1)^d-d,&2d=q+1.
\end{cases}
\]
The latter value is $1$ modulo $5$ or $4$ modulo $7$. In all cases the coefficient is nonzero.

\smallskip\noindent\textit{(ii).} Let $q=2^f\ge4$, $L=q/2$ and $r=L-1$. We first count the triples contributing to the coefficient. In $\mathbb F_2[X]$ we have $(1-X)^L=1-X^L$, so $(1-X)^{L-1}=1+X+\cdots+X^{L-1}$. Thus $c_r(k)$ counts the contributing triples modulo two. For integers $u,v$ set
\[
\Delta=\max(0,u,v)-\min(0,u,v).
\]
If $\Delta<L$, then
\begin{equation}\label{eq:binary-count}
c_r(u+qv)=L-\Delta\quad\text{in }\mathbb F_2.
\end{equation}
To see this, fix the difference pair $(u,v)=(i-l,j-l)$. The conditions
$0\le i,j,l\le L-1$ become
\[
-\min(0,u,v)\le l\le L-1-\max(0,u,v).
\]
This interval contains exactly $L-\Delta$ integers, and each such integer
$ l$ gives one triple $(i,j,l)=(l+u,l+v,l)$. Thus this difference
pair contributes $L-\Delta$ modulo two.

It remains to check that no other difference pair represents the same
residue class modulo $M$. Every exponent $E=u'+qv'$ arising from a triple in
$[0,L-1]^3$ satisfies
\[
|E|\le |u'|+q|v'|\le(q+1)(L-1)<M/2.
\]
Since $0,u,v$ lie in an interval of length $\Delta<L$, we have
$|u|,|v|\le\Delta\le L-1$. Hence $|u+qv|\le(q+1)(L-1)<M/2$ as well. Therefore two such exponents that
are congruent modulo $M$ must be equal as integers. If
$u'+qv'=u+qv$, then $u'\equiv u\pmod q$. But
$|u'-u|\le2(L-1)<q$, so $u'=u$ and then $v'=v$. This proves that
there is no second difference pair contributing to the same coefficient
$c_r(u+qv)$.

\smallskip\noindent We next choose an exponent in $\mathcal E_d$.
Take positive odd integers $s,t$ and put
\[
u=(s-t)/2,\qquad v=(s+t)/2.
\]
Here $v>0$ and $v-u=t>0$. Hence $\Delta=v$ if $s\ge t$, and $\Delta=v-u=t$ if $s<t$. In other words,
\[
\Delta=\max(t,(s+t)/2).
\]
Since $L$ is even, it suffices to make $\Delta$ odd and less than $L$ while keeping $u+qv$ in $\mathcal E_d$. Its residues modulo $q-1$ and $q+1$ are $s$ and $-t$, respectively. Choose $s,t$ from the following table.
\[
\begin{array}{c|cc}
\text{Condition}&s&t\\ \hline
 y\ge x & x & y\\[2pt]
 y<x,\ y\equiv3\pmod4 & x & (q+1-y)/2\\[2pt]
 y<x,\ y\equiv1\pmod4 & q-1-2x & y
\end{array}
\]
In the first row, $\Delta=y\le(q+1)/3<L$, since $V\ge3$ and $q\ge4$. Both $s=x$ and $t=y$ have the desired gcds.

In the second row, $q\equiv0\pmod4$ and $y\equiv3\pmod4$, so $t=(q+1-y)/2$ is odd and $t<L$. Also $y<x\le(q-1)/3$, whence
\[
t>\frac{q+1-(q-1)/3}{2}>\frac{q-1}{3}\ge x.
\]
Thus $\Delta=t$. Since $V$ is odd, $t=y(V-1)/2$ and $\gcd((V-1)/2,V)=1$, so $\gcd(t,q+1)=y$.

In the third row, $s=q-1-2x\ge x>y$, since $U\ge3$. As $x$ is odd and $y\equiv1\pmod4$,
\[
\Delta=(q-1-2x+y)/2\equiv1\pmod2,
\qquad \Delta<L,
\]
where the inequality follows from $y<x$. Moreover $s=x(U-2)$ and $\gcd(U-2,U)=\gcd(2,U)=1$, giving $\gcd(s,q-1)=x$.

Consequently, in all three rows,
\[
\Delta<L,\qquad \Delta\equiv1\pmod2,\qquad
\gcd(s,q-1)=x,\quad\gcd(t,q+1)=y.
\]
For even $q$, the integers $q-1$ and $q+1$ are coprime. Since
$d\mid(q-1)(q+1)$, this implies
$d=\gcd(d,q-1)\gcd(d,q+1)=xy$. The two gcd identities above therefore
give $\gcd(u+qv,M)=xy=d$. Finally, $L$ is even and $\Delta$ is odd, so
$L-\Delta$ is odd. Equation~\eqref{eq:binary-count} now gives
$c_r(u+qv)=1$ in $\mathbb F_2$.

The final assertion follows from (i) and (ii); for $q=2$ there is no divisor $d$ satisfying our assumptions, since $q-1=1$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Representatives for odd \texorpdfstring{$q>7$}{q > 7}}
Assume that $q$ is odd and $q>7$. Keep the notation $d,x,y,U,V$. Write $v_2$ for the $2$-adic valuation. We have $\gcd(q-1,q+1)=2$, so the larger of $v_2(q-1)$ and $v_2(q+1)$ is $v_2(M)-1$. Put
\[
h=v_2(M)-1,\qquad
j=\begin{cases}2,&v_2(d)=h+1,\\1,&v_2(d)\le h.\end{cases}
\]
Choose positive integers $i,l$ with $i$ odd. Require $l$ to be odd if $j=1$ and either $x$ is odd or $v_2(d)=h$. These conditions make the coordinates below integers and ensure the prescribed $2$-part of the exponent when necessary. Define
\begin{equation}\label{eq:representatives}
s=q-1-ix,\quad t=ljy,\qquad
a=(s-t)/2,\quad b=(s+t)/2.
\end{equation}

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:representatives}
Suppose that
\begin{equation}\label{eq:orbit-move}
\gcd(i,U)=\gcd(lj,V)=1,\qquad \frac{i}{U}+\frac{lj}{V}\le1.
\end{equation}
Then (i)--(iii) below hold. Moreover, (iv) gives a choice of $(i,l)$ satisfying these hypotheses.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item $a,b$ are integers with $0\le a<b<q$.
\item $\gcd(a+qb,M)=d$.
\item In the notation of Lemma~\ref{lem:local-coefficients},
\[
A=q-ix,\quad T=ljy,\qquad
A\equiv i/U,\quad T\equiv lj/V\pmod p.
\]
\item The choice $i=l=1$ satisfies the parity conditions above and \eqref{eq:orbit-move}.
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent\textit{(i).}
By \eqref{eq:orbit-move},
\[
ix+ljy=(q-1)\left(\frac{i}{U}+\frac{lj}{V}\right)+\frac{2lj}{V}<q+1.
\]
The left side is even. Indeed, $x$ and $y$ have the same parity, and if both are odd then $j=1$ and $l$ is odd. Hence $ix+ljy\le q-1$, or $0<t\le s<q-1$. As $s\equiv t\pmod2$, we obtain $0\le a<b<q$.

\smallskip\noindent\textit{(ii).}
Modulo $q-1$ and $q+1$, the exponent $a+qb$ has residues $s$ and $-t$, respectively. Thus
\[
\gcd(a+qb,q-1)=x,\qquad \gcd(a+qb,q+1)=y.
\]
Indeed, $\gcd(s,q-1)=x\gcd(U-i,U)=x$ and $\gcd(t,q+1)=y\gcd(lj,V)=y$. Since $\operatorname{lcm}(q-1,q+1)=M/2$, the two gcds give
\[
\gcd(a+qb,M/2)=\operatorname{lcm}(x,y)=\gcd(d,M/2).
\]
Here we use the elementary identity
$\gcd(k,\operatorname{lcm}(m,n))
=\operatorname{lcm}(\gcd(k,m),\gcd(k,n))$, which follows by comparing
prime-adic valuations. If $v_2(d)<h$, then the common gcd above has
$2$-adic valuation $v_2(d)$. Since $M/2$ contains the full $2^h$
part of $M$, this forces $v_2(a+qb)=v_2(d)$, so the same equality
holds with $M$ in place of $M/2$ and gives
$\gcd(a+qb,M)=d$.

It remains to consider $v_2(d)\ge h$. Because $d\mid M$ and
$v_2(M)=h+1$, there are only two possibilities:
$v_2(d)=h$ or $v_2(d)=h+1$. In either case, $x$ and $y$ contain the
full powers of two dividing $q-1$ and $q+1$, respectively. Thus $U,V$
are odd. We distinguish the two possibilities by computing the
$2$-adic valuation of $a+qb$. Using $2a=s-t$ and $2b=s+t$, we obtain
\begin{align*}
2(a+qb)&=(q+1)s+(q-1)t\\
&=(q+1)(q-1-ix)+(q-1)ljy\\
&=M(1-i/U+lj/V).
\end{align*}
Thus
\[
a+qb=\underbrace{\frac{M}{2UV}}_{v_2=h}\big((U-i)V+ljU\big).
\]
Since $U,V$ are odd and $i$ is odd, the integer $(U-i)V$ is even.
If $v_2(d)=h$, then $j=1$ and the imposed parity condition requires $l$ to be odd. Thus $ljU$ is odd, so the
bracket is odd. The factor $M/(2UV)$ has $2$-adic valuation $h$;
hence $v_2(a+qb)=h=v_2(d)$. If $v_2(d)=h+1$, then $j=2$, so
$ljU$ is even and the bracket is even. Therefore
$v_2(a+qb)\ge h+1=v_2(M)$, which gives
$v_2(\gcd(a+qb,M))=h+1=v_2(d)$. Together with the already established
odd part of the gcd, this proves $\gcd(a+qb,M)=d$ in both cases.

\smallskip\noindent\textit{(iii).}
Finally, $A=a+b+1=s+1=q-ix$ and $T=b-a=t=ljy$. Since $q=0$ in $\mathbb F_p$, $x=(q-1)/U\equiv-1/U$ and $y=(q+1)/V\equiv1/V$. This gives the asserted reductions of $A$ and $T$.

\smallskip\noindent\textit{(iv).} For the choice $i=l=1$, all parity conditions hold. If $j=1$, both gcds in \eqref{eq:orbit-move} are $1$ and $1/U+1/V\le1$. If $j=2$, both $U$ and $V$ are odd and at least three, so $\gcd(2,V)=1$ and $1/U+2/V\le1$.
\end{proof}

We call a pair $(i,l)$ admissible if it satisfies the parity conditions above and \eqref{eq:orbit-move}. By Lemma~\ref{lem:representatives}(iv), $(1,1)$ is admissible.

\subsection{Exclusion in odd characteristic}\label{sec:odd-exclusion}
We use the admissible pairs $(i,l)$ from \eqref{eq:representatives} and the corresponding coefficient coordinates $A,T$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:odd-witness}
Suppose $q$ is odd and $q>7$. The following statements hold:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item If $p=3$, there exists $k\in\mathcal E_d$ such that $c_{q-2}(k)\ne0$.
\item If $p\ge5$, there exist $k\in\mathcal E_d$ and $r\in\{q-2,q-3\}$ such that $c_r(k)\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each admissible pair $(i,l)$, let $k=a+qb$ be the representative in \eqref{eq:representatives}. The two coordinates from Lemma~\ref{lem:local-coefficients} satisfy
\[
 A=q-ix\equiv i/U,\qquad T=ljy\equiv lj/V\pmod p.
\]
For each fixed representative, write $Q=Q(A,T)$, with the polynomial $Q(A,T)$ as defined in Section~\ref{sec:coefficient-computation}.

\smallskip\noindent\textit{(i).} Here $q\ge9$. Write $v_3$ for the $3$-adic valuation, so $v_3(24)=1$. By Lemma~\ref{lem:local-coefficients}(ii), $c_{q-2}(k)$ is the reduction of the integer $-AQ/24$. Hence, it suffices to arrange $v_3(AQ)=1$. If $U=2$, use $i=l=1$. Then $j=1$ and
$A=q-x=(q+1)/2$. Since $q=3^f$ and $q>7$, we have $9\mid q$,
so $A\equiv 5\pmod9$ and in particular $3\nmid A$. Consequently,
\[
Q=A^2+3(T-1)^2-4
\equiv3\bigl(1+(T-1)^2\bigr)\pmod9.
\]
The factor $1+(T-1)^2$ is nonzero modulo three, because a square
modulo three is either zero or one. Thus $v_3(Q)=1$ and, since
$3\nmid A$, we have $v_3(AQ)=1$.

If $U>2$, take $(i,l)=(3,1)$. Both indices are odd, and the coprimality conditions in \eqref{eq:orbit-move} hold because $3\nmid UV$ (and $V$ is odd if $j=2$). To verify $3/U+j/V\le1$, note that
\[
\begin{array}{c|c|c}
\text{Case}&\text{Lower bounds}&3/U+j/V\\ \hline
 j=2 & U,V\ge5 &\le 3/5+2/5\\
 j=1,\ U\ge7 & V\ge2 &\le 3/7+1/2\\
 j=1,\ U=4,5 & V\ge4 &\le 3/4+1/4
\end{array}
\]
For the last row, $U\mid3^f-1$ forces $f$ even, so $q\equiv1\pmod8$ and $x$ is even. The value $V=2$ would make $y$ odd, and $3\nmid V$ excludes $V=3$. For the chosen representative, the coordinate formula gives
$A=q-3x=3(q/3-x)$. Since $f\ge2$, the integer $q/3$ is divisible
by three, whereas $3\nmid x$ because $x\mid q-1$. Hence
$3\nmid(q/3-x)$ and $v_3(A)=1$. Moreover,
$Q=A^2+3(T-1)^2-4\equiv-4\not\equiv0\pmod3$.
Thus $v_3(Q)=0$ and again $v_3(AQ)=1$. Since $24=3\cdot8$, the integer $-AQ/24$ is prime to $3$, giving the required nonzero coefficient.

\smallskip\noindent\textit{(ii).} Suppose $c_{q-2}(k)=c_{q-3}(k)=0$ for every $k\in\mathcal E_d$. Since $U\mid q-1$ and $V\mid q+1$, both are prime to $p$. In the rest of the proof, fractions denoting coordinates are interpreted in $\mathbb F_p$; inequalities between fractions are in $\mathbb Q$. For every representative given by Lemma~\ref{lem:representatives}(i)--(iii) with $AT\ne0$, Lemma~\ref{lem:local-coefficients}(iii) gives $Q(A,T)=R(T)=0$. In particular, these equations hold for the initial representative $(i,l)=(1,1)$, with $A=1/U$ and $T=j/V$ in $\mathbb F_p$.

\smallskip\noindent\textit{Excluded coordinate changes.} We first show that none of the following changes of the initial coordinates can arise from an admissible pair $(i,l)$:
\[
(3A,T),\qquad (A,3T),\qquad (A,2T),\qquad
(A,1/2-T)\quad\text{if }A=1/2.
\]
For the first three changes, both new coordinates are nonzero. Thus, if the new pair is $(A',T')$, we would also have $Q(A',T')=R(T')=0$. The differences are
\begin{align*}
 Q(3A,T)-Q(A,T)&=8A^2,\\
 Q(A,3T)-Q(A,T)&=12T(2T-1),\\
 Q(A,2T)-Q(A,T)&=3T(3T-2).
\end{align*}
The first difference is nonzero since $p\ge5$ and $A\ne0$. For the second, vanishing would force $2T-1=0$ since $12T\ne0$. But
\[
R(1/2)=(-1/2)(-3/2)(1/4+9/2-4)=9/16\ne0.
\]
For the third, vanishing would force $3T-2=0$, hence $T=2/3$. Since
\[
 R(2/3)=88/81,\qquad Q(A,2/3)=A^2-11/3,
\]
the relation $R(2/3)=0$ would give $p=11$, and $Q(A,2/3)=0$ would then force $A=0$. For the fourth change, assume $A=1/2$. Since $R(1/2)\ne0$, we have $T\ne1/2$, so the new coordinates are nonzero. Now
\[
 Q(A,1/2-T)-Q(A,T)=9(T-1/4).
\]
If this difference vanishes, then $T=1/4$. But
\[
 R(1/4)=-567/256,\qquad Q(1/2,1/4)=-33/16
\]
cannot both vanish in characteristic $p\ge5$, since $\gcd(567,33)=3$.

\smallskip\noindent\textit{Construction of an admissible pair.} It remains to find an admissible pair producing one of these four changes. The possible choices are summarized below; we verify their admissibility in the same order. The coordinates in the last column are taken in $\mathbb F_p$.
\[
\begin{array}{c|c|c}
\text{Condition}&(i,l)&\text{New coordinates}\\ \hline
j=2 &(1,2)&(A,2T)\\
j=1,\ U>2,\ 3\nmid U &(3,1)&(3A,T)\\
j=1,\ U>2,\ 3\mid U &(1,3)&(A,3T)\\
U=2,\ V\text{ odd}&(1,2)&(A,2T)\\
U=2,\ V\text{ even}&(1,V/2-1)&(A,1/2-T)
\end{array}
\]
First note that $V=2$ is impossible when $j=1$, because then $T=1/2$ and $R(T)\ne0$.

\smallskip\noindent\textit{Case 1: $j=2$.} Both $U,V$ are odd and at least three. The value $V=3$ gives $T=2/3$, which was excluded above using $Q(A,T)=R(T)=0$. The value $V=5$ gives $T=2/5$ and $R(2/5)=-144/625\ne0$ (here $p\ne5$ since $V\mid q+1$). Thus $V\ge7$. For $(i,l)=(1,2)$, no parity condition on $l$ is required, $\gcd(4,V)=1$, and
\[
\frac1U+\frac4V\le\frac13+\frac47<1.
\]

\smallskip\noindent\textit{Case 2: $j=1$ and $U>2$.} Since $V\ne2$, we have $V\ge3$. If $3\nmid U$, the pair $(3,1)$ has odd indices and $\gcd(3,U)=1$. Here $U\ge4$, and $3/U+1/V\le1$ unless $(U,V)=(4,3)$. In this exception, $T=1/3$ and $R(1/3)=-80/81=0$ force $p=5$. Since $3\mid5^f+1$, $f$ is odd. Hence $q\equiv5\pmod8$, so $x=(q-1)/4$ is odd while $y=(q+1)/3$ is even. This contradicts the common parity of $x,y$.

If $3\mid U$, then $3\nmid V$ by $\gcd(U,V)\mid2$, so $V\ge4$. The pair $(1,3)$ satisfies the coprimality and parity conditions. The inequality $1/U+3/V\le1$ holds for $U\ge6$ and also for $U=3$, $V\ge5$. The only exception is $(U,V)=(3,4)$, where
\[
R(1/4)=-567/256,\qquad Q(1/3,1/4)=-317/144.
\]
These values cannot both vanish since $\gcd(567,317)=1$.

\smallskip\noindent\textit{Case 3: $U=2$.} Necessarily $j=1$, and $A=1/2$. If $V$ is odd, then $y$ is even, so $x=(q-1)/2$ is even as well. Consequently $q\equiv1\pmod4$ and
\[
v_2(x)=v_2(q-1)-1=h-1,\qquad v_2(d)=h-1.
\]
Thus $l$ need not be odd. The value $V=3$ is impossible: $R(1/3)=0$ forces $p=5$, but $Q(1/2,1/3)=-29/12\ne0$ in this characteristic. Therefore $V\ge5$, and $(1,2)$ satisfies $\gcd(2,V)=1$ and $1/2+2/V\le1$.

If $V$ is even, the congruence $q\equiv1\pmod4$ would make $x$ even and $y$ odd. Hence $q\equiv3\pmod4$, so $x$ and $y$ are odd and $4\mid V$. For $l=V/2-1$ we have $l>0$ and $l$ odd. Any common divisor of $l$ and $V$ divides $V-2l=2$, hence $\gcd(l,V)=1$. Finally $1/2+l/V<1$, as required.

In every case the indicated pair is admissible and produces an excluded change of coordinates. This contradicts simultaneous vanishing of the two coefficients on $\mathcal E_d$ and proves (ii).
\end{proof}

\Needspace{5\baselineskip}
\begin{proof}[Proof of Main Theorem~\ref{thm:main2}]
Let $d=M/n$. Since $\nu$ is regular and $\omega_\nu\ne1$, neither $q-1$ nor $q+1$ divides $d$. Suppose $|\widehat b_\nu(s)|=1$ for all $s\in \mathbb F_q$. By Proposition~\ref{prop:additive-criterion}, condition (1) of Theorem~\ref{thm:criterion} holds. Lemma~\ref{lem:orbit-vanish} then gives $c_r(k)=0$ for all $r\ge1$ and $k\in\mathcal E_d$. This contradicts Lemma~\ref{lem:even-or-small} when $q$ is even or $q\in\{3,5,7\}$, and Lemma~\ref{lem:odd-witness} otherwise. The assertion about the translates follows from Proposition~\ref{prop:additive-criterion}.
\end{proof}

\Needspace{5\baselineskip}
\paragraph{AI assistance.} This article, including its mathematical results, proofs, and exposition, was generated by AI under the author's guidance. The author takes full responsibility for its contents.

\end{document}